\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1.15in]{geometry}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Aa}{\mathcal A}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sh}{\operatorname{sh}}

\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\leL}{\leq_L}
\newcommand{\leR}{\leq_R}
\newcommand{\leLR}{\leq_{LR}}

\title[Integral and Hecke-algebra semicontinuity]{Integral and Hecke-algebra semicontinuity of Kazhdan--Lusztig cells in type $B$}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}

\begin{document}
\begin{abstract}
Kazhdan--Lusztig cells of a finite Coxeter group can merge when a
weight reaches a wall. A character identity at the wall leaves open
how the corresponding integral cell lattices fit together.
We construct filtrations of the wall lattices with a common adapted
basis, extend them to order-preserving Hecke specializations and prove
Bonnaf\'e's semicontinuity conjectures in type $B$.
For positive noncritical weights in type $B$ we prove the cellularity
and generic labelling conjectures of Bonnaf\'e and Jacon for their
prescribed domino basis.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

The canonical basis of Kazhdan and Lusztig \cite{KL} gives a
partition of a Coxeter group into cells and a representation on
each cell. In Lusztig's unequal-parameter theory
\cite{LusztigCells,LusztigBook} this partition depends on a weight
function, a map additive on length-additive products. Bonnaf\'e
\cite{BonnafeSemi} asks how the partition and the integral cell
representations vary with the weights. In the plane of weights
$a,b$ on the long and short simple reflections of the signed
permutation group $W(B_n)$, the lines of an arrangement separate
the open chambers. On a boundary, his Conjecture A prescribes the
cell equivalences generated by the incident chambers and the
zero-weight reflections. Conjecture B asks for filtrations of the
boundary modules over the integral group ring. The character
identity obtained by taking the sum over the sections is his
Conjecture $B^-$.

For $a,b>0$ with $b>(n-1)a$ the cell description is due to
Bonnaf\'e and Iancu \cite{BI,BonnafeAsym}. The calculation of the
$\mathbf a$-function \cite{GIa} and Geck's parabolic induction
and relative basis theorems \cite{GeckInd,GeckRelative} also apply
in this range. In the other chambers the combinatorial model comes
from domino insertion \cite{BarbaschVogan,GarfinkleI,GarfinkleII,GarfinkleIII}
with a variable staircase core \cite{vanLeeuwen,Lam}. Bonnaf\'e,
Geck, Iancu and Lam \cite{BGIL} proposed a description of cells by
such tableaux. Bonnaf\'e's inclusions, with their correction
\cite{BonnafeCells,BonnafeErratum}, are complemented by the results
on tableau equivalence and plactic relations
\cite{PietrahoEquiv,PietrahoKnuth,Taskin}, rank changes and characters
\cite{PietrahoRelation,PietrahoConstruct,PietrahoModules}, and Vogan
classes \cite{Howse,HowsePietraho}. Tang's theorems
\cite{TangP,TangDomino} supply the positive-weight cell
classification and the wall character formula on the lower-rank
side. We use a change of core to compare it with the other side.

At a zero weight, the semidirect-product description of
\cite{BonnafeSemi,BonnafeDyer} identifies the subgroup from which a
cell module is induced. For $b=0$ this subgroup has type $D$.
The special tableaux and operators of
\cite{McGovernD,McGovernErrata,GarfinkleVogan,PMG} give the
description inside this subgroup. We use the path model of
\cite{ZhangMolecules} to compare the two relations in the small
parabolic subgroups needed for the passage to $W(B_n)$.

The integral question also arises for cellular algebras
\cite{GL}. Geck's constructions \cite{GeckMurphy,GeckLeading,GeckFiniteCellular}
give cellular bases under suitable assumptions on the parameters
and the coefficient ring. Bowman \cite[Theorems~A and B]{Bowman}
constructs graded cellular bases for cyclotomic Hecke algebras.
For the Specht modules of Dipper, James and Murphy \cite{DJM},
the comparison with asymptotic cell modules is due to Geck, Iancu
and Pallikaros \cite{GIP}. Bonnaf\'e and Jacon ask about a particular
basis and order \cite[\S\S4.2--4.3]{BonnafeJacon}. Their Conjecture B
takes up \cite[\S2.2, Conjecture~C]{BGIL} with the normalization
explained in \cite[Remark~4.2]{BonnafeJacon}. Their Conjecture B$'$
specifies the generic label of every cell module. Bonnaf\'e's
single-author Conjecture C \cite[\S5.D]{BonnafeSemi} concerns
semicontinuity.

Two methods enter the proofs. We combine the integral transition
matrix argument of \cite[Lemma~4.10]{TangP} with intersections of
spans in two triangular bases. For the order of the prescribed basis
we use the rational Cherednik category $\mathcal O$ and its
Knizhnik--Zamolodchikov functor \cite{GGOR}, highest-weight covers
\cite{Rouquier}, and the charged contents of \cite{DunklGriffeth,CGG}.
The local comparison in \cite[\S4.2]{TangP} and its coordinate
form in \cite[Lemmas~4.1--4.2]{ZhangOrder} allow us to separate
adjacent cell factors whose shapes violate the proposed order.

We use $Y$ for the fine cell partitions and $X$ for the coarse
ones. A cell quotient is the span of the coordinates weakly below
the cell modulo those strictly below it. A lower set contains all
elements below any of its elements. A basis is unitriangular if
each vector differs from the corresponding reference vector by a
combination of earlier vectors. For the Hecke basis $C_w$ with
negative lower exponents, $\dagger$ is the automorphism sending
a standard generator $T_s$ to $-T_s^{-1}$. A domino shape
$\lambda$ determines an ordered pair of partitions by separating
the integers $\lambda_i+k-i$ for $1\le i\le k$ into even and odd
lists using the padding convention of Section~\ref{sec:prelim}. We use this pair, called the
two-quotient, to transport ordinary partition dominance to the labels.
\begin{theorem}[Main results]\label{thm:main}
\begin{enumerate}
\item Let $R$ be a domain and let a finite free $R$-algebra
have two unitriangular bases on the same ordered set with the cell
preorders and anti-involution of Section~\ref{sec:lattices}.
Suppose that the fine partitions refine the coarse ones, that
distinct fine left cells in each fine two-sided cell are incomparable
and that, over a splitting field, the algebra is semisimple with one
simple label per fine two-sided cell. Let its fine left cells afford
the corresponding simples. If the character of each coarse left cell
is the sum of the characters of its fine left cells, the coarse cell
quotients have integral filtrations by the fine quotients, grouped
by fine two-sided cells. One basis of each coarse quotient is adapted
to all fine two-sided lower sets. The intersection formulas for the
filtrations commute with arbitrary scalar extension.
\item Bonnaf\'e's Conjectures A and B \cite[\S5.D]{BonnafeSemi} hold for $W(B_n)$, $n\geq2$, with essential hyperplanes
\[
 a=0,\quad b=0,\quad b=\pm ia\quad (1\leq i<n),
\]
where $a,b$ are as above. This proves his Conjecture C. At a wall
$b=ia$ with $a>0$ and $1\le i<n$, every nonzero one-sided section
can be taken to be a single fine cell module.
\item For a finite Coxeter group let $Y$ take values in a
totally ordered abelian group and let $X=\psi\circ Y$ for a weakly
order-preserving homomorphism of ordered groups. Assume refinement and incomparability as in (1),
with each fine two-sided cell invariant under inversion. Require
the simple labels and character identities of (1) after setting
all parameters equal to $1$.
The filtrations exist over the Hecke algebra with parameter $X$,
with specialized fine modules as sections, grouped as in (1).
In type $B$, specialization from an infinitesimal chamber
perturbation gives cellular two-sided layers with the cellular data
induced from that chamber.
\item In type $B$ with $a,b>0$ and $b\ne ia$ for
$1\le i<n$, the original domino-indexed elements $C_w^\dagger$
form a cellular basis for the transported dominance order. The
generic Specht module with ordered pair of partitions $\lambda$
is the simple module labelled by $\lambda$. Thus Conjectures B
and B$'$ of Bonnaf\'e and Jacon hold. The two-sided preorder
implies dominance in this assertion.
\end{enumerate}
\end{theorem}

Section~\ref{sec:prelim} collects the Hecke, cellular and domino conventions, the conjectures and the external cell-theoretic inputs. Section~\ref{sec:lattices} proves the intersection and transfer results, including the simultaneous lower-set basis. Section~\ref{sec:semi} establishes the type $B$ application at positive ratios, on the coordinate axes and at the origin. Section~\ref{sec:hecketransfer} treats order-preserving parameter specializations and cellular wall sections. Section~\ref{sec:BJ} proves the precise Bonnaf\'e--Jacon statements.

\section{Preliminary}\label{sec:prelim}

\subsection{Hecke algebras, cells and cellularity}

Let $(W,S)$ be a finite Coxeter system with length function $\ell$ and Coxeter matrix $(m(s,s'))$. For $I\subseteq S$, write $W_I=\langle I\rangle$ for the standard parabolic subgroup. We use Bruhat order, so $y\le w$ if a reduced expression for $y$
is a subword of a reduced expression for $w$. The sign character is
$\sgn(w)=(-1)^{\ell(w)}$. Let $\Gamma$ be a totally ordered abelian group, written additively, and $\Aa=\ZZ[\Gamma]$ its group ring, with basis $\{v^g:g\in\Gamma\}$ and multiplication $v^gv^h=v^{g+h}$. A weight function is a map $L:W\to\Gamma$ additive on length-additive products, with $L(1)=0$. Its values on $S$ are constant on conjugacy classes of simple reflections. For type $B_n$, write $W_n=W(B_n)$ for the group of signed permutations $w=(w_1,\ldots,w_n)$ whose absolute values form a permutation of $1,\ldots,n$. Right multiplication by $t$ negates the first letter and right multiplication by $s_i$ interchanges positions $i,i+1$ ($1\leq i<n$). These are the simple generators; put $a=L(s_i)$ and $b=L(t)$, and set $W_0=\{1\}$. For $n=1$ only the weight $b$ is needed.

The Hecke algebra $\Hh=\Hh(W,L)$ is free over $\Aa=\ZZ[\Gamma]$ with basis $(T_w)_{w\in W}$ and multiplication rule
\[
 T_sT_w=\begin{cases}
 T_{sw},&\ell(sw)>\ell(w),\\
 T_{sw}+(v^{L(s)}-v^{-L(s)})T_w,&\ell(sw)<\ell(w).
 \end{cases}
\]
In particular, $(T_s-v^{L(s)})(T_s+v^{-L(s)})=0$. The inversion anti-involution $*$ is $\Aa$-linear and satisfies $T_w^*=T_{w^{-1}}$. The bar involution is semilinear with $\overline{v^g}=v^{-g}$ and $\overline{T_w}=T_{w^{-1}}^{-1}$. Define $\Aa_{<0}$ and $\Aa_{>0}$ as the additive subgroups spanned by monomials of strictly negative and strictly positive exponent, respectively. We use the two bar-invariant bases: $C_w^-$ is congruent to $T_w$ modulo $\sum_{y<w}\Aa_{>0}T_y$, and $C_w^+$ is characterized by
\[
 \overline{C_w^+}=C_w^+,\qquad
 C_w^+\in T_w+\sum_{y<w}\Aa_{<0}T_y.
\]
Both bases exist by the Kazhdan--Lusztig construction \cite{LusztigBook}. The $\Aa$-linear algebra involution $\dagger$, specified by $T_s^\dagger=-T_s^{-1}$, commutes with $*$ and satisfies
\begin{equation}\label{eq:dagger}
 C_w^-=(-1)^{\ell(w)}(C_w^+)^\dagger.
\end{equation}
The two bases therefore give identical preorders (for either sign of a weight). Unless specified otherwise, we abbreviate $C_w^+$ to $C_w$.

Write $h_{x,y,z}$ for the coefficient of $C_z$ in $C_xC_y$. Define the left and right descent sets $\mathcal L(w)=\{s\in S:\ell(sw)<\ell(w)\}$ and $\mathcal R(w)=\{s\in S:\ell(ws)<\ell(w)\}$. The left preorder $\leL$ is generated by $z\leL y$ whenever $h_{s,y,z}\neq0$ for some simple reflection $s$. The right preorder $\leR$ is defined by right multiplication and the two-sided preorder $\leLR$ is generated by both. The equivalence relations obtained by requiring comparison in both directions are written $\sim_L$, $\sim_R$, and $\sim_{LR}$. Their classes are the left, right, and two-sided cells. For a left cell $\mathfrak l$, let $V_{\mathfrak l}$ be its cell module: the quotient of the span of the $C_w$ lying weakly below $\mathfrak l$ by the span of those lying strictly below it. Its distinguished coordinate basis is indexed by $w\in\mathfrak l$. The definition for a two-sided cell gives a bimodule quotient. We call a submodule \emph{coordinate} when it is spanned by a subset of the indicated basis. The same terminology is used for subquotients of coordinate modules, with their inherited bases. A lower set contains every element below any of its elements. The coordinate span of a lower set is an ideal of the appropriate kind; a linear extension of its cell order gives a filtration with sections the corresponding cell quotients. Inversion exchanges the left and right preorders. For positive weights the right descent set is constant on each left cell and the left descent set is constant on each right cell \cite[\S8]{LusztigBook}.
We will also use the diagonal term in the multiplication formula
\cite[Theorem~6.6]{LusztigBook}. For nonnegative weights with $L(s)>0$ and $C^+$ it gives
\[
 [C_w]T_s C_w=
 \begin{cases}
 v^{L(s)},&s\in\mathcal L(w),\\
 -v^{-L(s)},&s\notin\mathcal L(w).
 \end{cases}
\]
Here $[C_w]$ extracts the $C_w$ coefficient. This formula holds
in every cell quotient containing the coordinate $w$. If some other weights vanish, write $w=ku$ in the
zero-weight decomposition $W=K\ltimes N$ of
\cite[Proposition~2.10 and Corollary~2.13]{BonnafeSemi}.
Multiplication by $T_s$ on $T_kC_u$ is transported to
multiplication by $T_{k^{-1}sk}$ on $C_u$ in $N$. Its descent
test agrees with that for $s$ on $w$. At augmentation $v^g=1$,
the $C^-$ rule has the opposite signs by \eqref{eq:dagger}.

\subsection{Cellular bases and leading coefficients}

Let $R$ be a commutative ring and $H$ a finite free $R$-algebra with an $R$-linear anti-involution $*$. A cellular datum \cite{GL} consists of a finite poset $\Lambda$, finite index sets $M(\lambda)$, and a basis $c^\lambda_{S,T}$ indexed by $\lambda\in\Lambda$ and $S,T\in M(\lambda)$. Its axioms are $(c^\lambda_{S,T})^*=c^\lambda_{T,S}$ and
\[
 h c^\lambda_{S,T}\equiv
 \sum_{U\in M(\lambda)} r_h(U,S)c^\lambda_{U,T}
 \pmod{H(<\lambda)}
\]
for $h\in H$, with coefficients independent of $T$. Here $H(<\lambda)$ is the span of the basis vectors with strictly smaller labels. The coefficients define the action on the free cell module $\Delta_\lambda$, whose basis is indexed by $M(\lambda)$. The cell-layer multiplication is given by a symmetric bilinear form $\phi_\lambda$:
\[
 c^\lambda_{S,T}c^\lambda_{U,V}
 \equiv \phi_\lambda(T,U)c^\lambda_{S,V}\pmod{H(<\lambda)}.
\]
A cellular layer refers to this subquotient with its multiplication, involution and bimodule actions.
As an $R$-module it is $\Delta_\lambda\otimes_R\Delta_\lambda^*$,
where the star on the second copy means that $h$ acts on the right
by $h^*$ on the left. The two tensor factors record the two basis
indices. These formulas are preserved by extension of scalars
\cite[\S2]{GL}, \cite[Corollary~3.2]{GeckFiniteCellular}.

For positive integral weights, using $\deg_v0=-\infty$, define $\mathbf a(z)=\max_{x,y}\deg_v h_{x,y,z}$ in the negative-exponent convention $C=C^+$. Lusztig's properties P1--P15 are stated in \cite[\S14.2]{LusztigBook}. We use P4 ($x\leq_{LR}y$ implies $\mathbf a(x)\geq\mathbf a(y)$), P9 ($x\leq_Ly$ and $\mathbf a(x)=\mathbf a(y)$ imply $x\sim_Ly$), its right analogue P10, and P15. The latter states, for $\mathbf a(w)=\mathbf a(y)$ and independent variables $u,v$, the identity
\[
 \sum_z h_{w,x',z}(u)h_{x,z,y}(v)
 =\sum_z h_{x,w,z}(v)h_{z,x',y}(u).
\]
Taking the top coefficient in one variable of P15 gives the
commutation of the other action with the corresponding action by
leading coefficients on the cell quotient
\cite[proof of Theorem~18.9, (a)--(b), revised edition]{LusztigBook}.
Thus P4 and P9 imply that distinct left cells in one two-sided cell are incomparable. Under P1--P15, the multiplication of the asymptotic algebra $J$ on its basis $(j_w)$ is
\[
 j_xj_y=\sum_z [v^{\mathbf a(z)}]h_{x,y,z}\,j_z.
\]
In this convention the usual inverse index in the definition of $\gamma$ is absorbed into the formula. Its involution is $j_w^*=j_{w^{-1}}$ \cite[\S18]{LusztigBook}. Let $\tau(T_w)=\delta_{w,1}$ be the canonical symmetrizing trace. For $\tau(C_w)\ne0$ set $\Delta(w)=-\deg_v\tau(C_w)$ and $n_w=[v^{-\Delta(w)}]\tau(C_w)$. The distinguished set is $\mathcal D=\{w:\Delta(w)=\mathbf a(w)\}$, with $\Delta(w)=+\infty$ when $\tau(C_w)=0$. By P6 and P13, its elements are involutions and there is exactly one in each left cell; the identity of $J$ is $\sum_{d\in\mathcal D}n_dj_d$. In the equal-parameter finite Weyl-group case the relevant properties hold \cite[\S15]{LusztigBook,EW}; in particular $\sim_{LR}=\sim_L\vee\sim_R$.

\subsection{Domino tableaux and elementary operations}

A partition $\lambda=(\lambda_1,\lambda_2,\ldots)$ is a weakly
decreasing sequence of nonnegative integers of finite sum $|\lambda|$.
For such a partition we identify its diagram with the squares $(i,j)$, $1\leq j\leq\lambda_i$. Row and column indices start at one. A domino consists of two squares with a common edge. A removable domino, also called a domino corner, is one whose removal leaves a partition diagram. Repeated removal of domino corners leaves the unique $2$-core, which is a staircase $\delta_r=(r,r-1,\ldots,1)$ (with $\delta_0=\varnothing$); a partition of size $|\delta_r|+2n$ with this core belongs to $\Lambda_r(n)$. A standard rank-$r$ domino tableau is a chain of partitions from $\delta_r$ to $\lambda$ obtained by adding one domino at a time; its added dominoes are labelled $1,\ldots,n$ in order and the core is filled with zeroes. Equivalently, the positive labels form pairs of adjacent squares and the entries weakly increase along rows and columns. We use $d(T)$ for the removable domino labelled $n$ in $T$ and $T^-$ for the tableau obtained by removing it. Transposition of partitions and tableaux is denoted by $\top$.

Write $M_r(\lambda)$ for the set of standard rank-$r$ domino tableaux of shape $\lambda$ with $n$ labelled dominoes. The rank-$r$ domino correspondence is the bijection
\begin{equation}\label{eq:RS}
 G_r:W_n\longrightarrow\coprod_{\lambda\in\Lambda_r(n)}
     M_r(\lambda)\times M_r(\lambda),\qquad
 w\longmapsto(P^r(w),Q^r(w)).
\end{equation}
We use the conventions of \cite{vanLeeuwen,Taskin,Lam}. Positive letters insert horizontally into the first row; negative letters insert vertically into the first column; each insertion restores displaced dominoes by the domino bumping rules. The recording tableau records the two new squares at each insertion. Inverse insertion removes the indicated last corner from the insertion shape and returns the previous insertion tableau and the last signed letter. The following standard properties will be used:
\begin{align}
 G_r(w^{-1})&=(Q^r(w),P^r(w)),\label{eq:inverse}\\
 G_r(w_0w)&=((P^r(w))^\top,(Q^r(w))^\top),\label{eq:transpose}
\end{align}
where $w_0=(-1,-2,\ldots,-n)$ is the longest element of $W_n$. The restriction of $Q^r(w)$ to its labels $1,\ldots,n-1$ is the recording tableau of the prefix $(w_1,\ldots,w_{n-1})$ after standardizing the absolute values (retaining signs). The corresponding insertion tableau standardizes in the same way. These facts follow from the insertion and inverse insertion rules; see also \cite[\S2]{PietrahoRelation} and \cite[\S4.1]{TangP}.
\subsection{Two-quotients and the sign of a signed permutation}

A bipartition $(\alpha,\beta)$ of $n$ is an ordered pair of
partitions with $|\alpha|+|\beta|=n$. A standard Young tableau
fills a diagram with distinct entries increasing along rows and
columns. A standard bitableau is a pair of such tableaux filled
jointly with $1,\ldots,n$. Its shape is the ordered pair of shapes.
The spin of a domino tableau is half the number of its vertical dominoes.
For $k$ at least the number of rows of $\lambda$, the beta numbers of $\lambda$ at length $k$ are $p_i=\lambda_i+k-i$, $1\leq i\leq k$. They are distinct nonnegative integers. Separating them according to parity, subtracting the parity and dividing by two, and then subtracting the runner staircases from the decreasing lists gives the two-quotient. We fix the convention
\begin{equation}\label{eq:quotient}
 q_r(\lambda)=(\alpha,\beta),\qquad k\equiv r+1\pmod2,\qquad\text{even runner first}.
\end{equation}
Increasing $k$ by two leaves the pair unchanged. The empty quotient corresponds to $\delta_r$, while $|\alpha|+|\beta|=n$. Increasing $k$ by one interchanges the two runners. Transposition gives $q_r(\lambda^\top)=(\beta^\top,\alpha^\top)$. Removing a domino from a partition corresponds to removing a box from one component of its quotient. This is the usual two-runner abacus correspondence, with the convention in \cite[\S4.1]{TangP}. It also identifies the number of standard domino tableaux with the number of standard bitableaux of the quotient.
Write $E^{\alpha,\beta}$ for the corresponding irreducible $W_n$-module, with second component belonging to the nontrivial character of the coordinate sign subgroup. If $f^\alpha$ denotes the number of standard Young tableaux of shape $\alpha$ (and $f^\varnothing=1$), its dimension is $\binom n{|\beta|}f^\alpha f^\beta$. A sign character has weight $m$ if it is nontrivial on
exactly $m$ of the $n$ coordinate factors. By the wreath-product construction, its restriction to the coordinate sign subgroup contains each sign character of weight $|\beta|$ with multiplicity $f^\alpha f^\beta$ \cite[\S2]{McGovernD}.
 Tensoring with $\sgn$
interchanges and transposes the two partitions. In a positive
noncritical chamber, meaning $a,b>0$ with $b\ne ia$ for
$1\le i<n$, we use $q_r(\lambda)$ as the label of the shape
$\lambda$ for $C^-$. For $C^+$ the label is
$(\beta^\top,\alpha^\top)$ if $q_r(\lambda)=(\alpha,\beta)$.
The cell theorem underlying this labelling is stated in (H1) below.

\subsection{Semicontinuity, representation orders and zero parameters}\label{subsec:semiprelim}

For a weight function $X$ (including weights which vanish on simple reflections), write $\sim^X_?$ and $\leq^X_?$ for the cell relation and preorder, where $?\in\{L,R,LR\}$. If $C$ is a cell, let $I_C^+$ be the span of all KL coordinates lying weakly below $C$ in the corresponding preorder, and let $I_C^-$ be the span of those strictly below it. The quotient $I_C^+/I_C^-$ is a left, right, or two-sided cell module according to $?$; in the two-sided case it is a bimodule. After augmentation $v^g\mapsto1$ we denote the resulting $\ZZ W$-module or bimodule by $M_C^X$. Its character after scalar extension to $\CC$ is denoted by $\chi_C^X$. The sign convention in this definition can be changed simultaneously for all weights by \eqref{eq:dagger}; after augmentation the change is twisting the appropriate action(s) by the sign character. Thus the existence of the filtrations considered below does not depend on which of the two KL conventions is used.

For weights $a,b$ in an ordered abelian group, the signs of the linear forms defining a rational central hyperplane arrangement determine its facets. A chamber is a facet on which none of the defining forms vanish, and a facet is incident to a chamber if it is in its closure (in the positive-subset formulation of \cite[\S3]{BonnafeSemi}, this is the corresponding incidence relation). The join of equivalence relations is the equivalence relation generated by their union. In Bonnaf\'e's Conjecture A, cell partitions are constant on facets; on a boundary they are generated by the incident chamber relations and the translations by the parabolic subgroup generated by zero-weight reflections, on the left, right or both sides as appropriate. For two parameters $X,Y$, with $X$ on the closure of the chamber of $Y$, let $C=\bigsqcup_{i\in I}C_i$ be the decomposition of an $X$-cell into $Y$-cells. Conjecture B asserts a partition $I=\bigsqcup_{k=1}^d I_k$ and a filtration $0=F_0\subseteq\cdots\subseteq F_d=M_C^X$ by modules of the appropriate kind with
\begin{equation}\label{eq:semiB}
 F_k/F_{k-1}\cong\bigoplus_{i\in I_k}M_{C_i}^Y,
 \qquad C_i\leq^Y_? C_j\Longrightarrow k\leq l\quad(i\in I_k,\ j\in I_l).
\end{equation}
Conjecture $B^-$ asks only for the corresponding character identity. Conjecture C of \cite[\S5.D]{BonnafeSemi} is the assertion that A and B hold for type $B_n$ with essential hyperplanes $a=0$, $b=0$, and $b=\pm ia$ for $1\leq i<n$. This is different from Conjecture C of \cite[\S2.2]{BGIL}.

We recall the needed rank-change rule \cite{GarfinkleII,PietrahoRelation,PietrahoSign}. At rank $q$, a square outside the core is called variable if its row and column indices have sum congruent to $q$ modulo two, and fixed otherwise. Each labelled domino has one square of each type. Moving through a cycle replaces the dominoes in that cycle by their alternative dominoes, keeping the fixed squares and labels. In the alternative-domino rule, a domino containing a fixed square $(i,j)$ and either $(i+1,j)$ or $(i,j-1)$ is redirected to $(i-1,j)$ or $(i,j+1)$ according as its label is less or greater than the entry in $(i-1,j+1)$; in the other orientation, compare the entry at $(i+1,j-1)$ and redirect to $(i,j-1)$ or $(i+1,j)$. Entries in the core or beyond the top or left boundary are treated as zero, and missing entries in the positive quadrant as infinity. Cycles are the connected classes obtained by the overlaps of these alternative dominoes with the original ones, with core-boundary endpoints treated by the rank-change rule. A closed cycle keeps the shape; an open cycle exchanges a beginning variable square for an ending variable square, or absorbs the beginning square into the enlarged core. Distinct open cycles have disjoint endpoints. A core cycle is one adjacent to the core. For a pair $(T,T)$ of equal insertion and recording tableaux, rank elevation from $q$ to $q+1$ is moving through the cycles adjacent to the core and enlarging the core; moving through any selection of noncore open cycles is independent of this operation. The simultaneous moves keep the labelled fixed squares; closed cycles do not alter the diagram. More precisely, among the variable
corners outside $\delta_{q+1}$ the removable ones are exactly
the beginning squares of noncore open cycles. The addable ones
are the ends of the noncore and core open cycles together. These
are the holes and corners $HC(p)$ of the shape $p$ described in
\cite[p.~417, between Definitions~2.10 and~2.11]{PietrahoConstruct}.
These facts use the order-independence of moving through cycles in \cite[Propositions~1.5.28--1.5.31]{GarfinkleI}, and the diagonal-pair case of the minimal-moving-through theorem, \cite[Theorem~3.1 and Corollary~3.11]{PietrahoRelation}. We will use the spin identity $\ell_t(w)=\operatorname{spin}(P^q(w))+\operatorname{spin}(Q^q(w))$, where $\ell_t(w)$ is the number of negative letters of $w$ (equivalently, the number of occurrences of $t$ in a reduced expression). See \cite[Lemma~8]{Lam} and \cite{PietrahoSign}.

\subsection{Positive-parameter type \texorpdfstring{$B$}{B} inputs}\label{subsec:inputs}

We recall the following type $B$ results of \cite[Theorem~1 and \S4]{TangP} and \cite[Theorem~1.1, Proposition~3.1 and (3.15)]{TangDomino}, together with the leading-coefficient theorem of \cite{BGIL}. We refer to them by (H1)--(H3). The abstract filtration results do not require these type-specific results.
\begin{enumerate}
\item[(H1)] For positive integral weights $ra<b<(r+1)a$, the left, right and two-sided cells are the $Q^r$-fibres, $P^r$-fibres and shape fibres, respectively. Each left cell affords the irreducible indexed by its shape via $q_r$ in the $C^-$ convention. In the asymptotic range $b>(n-1)a$, one has the asymptotic description of \cite{BI,BonnafeAsym,GeckRelative}.
\item[(H2)] If $b=ra$, $1\leq r<n$, each cell relation is the join of the two adjacent chamber relations. A left cell is the union of the rank-$(r-1)$ recording fibres of a class under noncore open-cycle moves. There is exactly one recording tableau of each shape in this class, and its ordinary cell character in the $C^-$ convention is the sum of the irreducibles indexed by those shapes.
For the join and the lower-rank character formula see
\cite[Theorem~1.1, Proposition~3.1 and (3.15)]{TangDomino}.
For the earlier character description with its hypotheses see
\cite[Theorem~5.6]{PietrahoModules}.
\item[(H3)] The required positive-parameter P1--P15 properties hold. In a noncritical chamber the leading-matrix-coefficient theorem for type $B$ \cite[Theorem~2.1, Remark~2.2 and Proposition~2.3]{BGIL}, together with \cite[\S4]{TangP}, gives signed matrix units in each two-sided component of $J$:
\[
 j_{w(S,T)}\longmapsto\epsilon_{S,T}E_{S,T},
 \qquad \epsilon_{S,T}=\epsilon_{T,S}\in\{1,-1\}.
\]
Here $w(S,T)$ is the unique element corresponding to $(S,T)$ in \eqref{eq:RS}; $E_{S,T}$ is the matrix unit in row $S$ and column $T$. The involution is matrix transposition, and the indices are the insertion and recording tableaux.
For the cellular construction from these coefficients, see
\cite[Example~4.2]{GeckFiniteCellular} and
\cite[Remark~5.1 and Theorems~5.2 and~5.5]{GeckLeading}.
\end{enumerate}

\subsection{The Bonnaf\'e--Jacon datum and local comparison}\label{subsec:BJprelim}

We retain the two KL conventions of Section~\ref{sec:prelim}; Bonnaf\'e--Jacon use the negative-exponent basis, our $C_w=C_w^+$, before applying $\dagger$. Let $\operatorname{Bip}(n)$ denote the set of ordered bipartitions of $n$. If $\lambda,\mu$ are partitions of equal size, write $\lambda\unlhd\mu$ if $\sum_{i=1}^k\lambda_i\leq\sum_{i=1}^k\mu_i$ for every $k$. Transport this order to $\operatorname{Bip}(n)$ by $q_r$, writing $\unlhd_r$ for the transported order. The standard domino-to-bitableau bijection $\widetilde q_r$ records, at each domino addition in the chain of shapes, the box added to one of the two quotient components; it preserves the label of the addition and has shape map $q_r$. This is the bijection of \cite[\S3.1, (3.1)]{BonnafeJacon}, with the ordered quotient convention \eqref{eq:quotient}. In their notation the pair $(S_r(w),T_r(w))$ is $(\widetilde q_r(P^r(w)),\widetilde q_r(Q^r(w)))$. For $b>(n-1)a$ they allow any rank $r\ge n-1$ (including the asymptotic bitableau convention). In this range the orders $\unlhd_r$ coincide with the usual bipartition dominance order $\unlhd_\infty$ \cite[Remark~3.2]{BonnafeJacon}: $(\alpha,\beta)\unlhd_\infty(\gamma,\delta)$ if, for every $j\ge1$, $\sum_{i\le j}\alpha_i\le\sum_{i\le j}\gamma_i$ and $|\alpha|+\sum_{i\le j}\beta_i\le|\gamma|+\sum_{i\le j}\delta_i$.

For $a,b>0$ and $b\notin\{a,2a,\ldots,(n-1)a\}$ let $r$ be the rank of the noncritical chamber, as in (H1). Bonnaf\'e--Jacon's Conjecture B \cite[\S4.2]{BonnafeJacon} prescribes the cellular datum with poset $(\operatorname{Bip}(n),\unlhd_r)$, standard bitableau index sets, inversion involution, and basis
\begin{equation}\label{eq:BJbasis}
 \mathcal C_{S,T}=C_{w(S,T)}^\dagger.
\end{equation}
Here we have identified each bitableau with its inverse image under $\widetilde q_r$. The basis in \eqref{eq:BJbasis} is prescribed, not a basis obtained by an arbitrary elementwise change of signs. Conjecture B$'$ \cite[\S4.3]{BonnafeJacon} states that the cell module $S_\lambda$ of this datum, over the fraction field $K$ of $\Aa$, is the generic simple module $V_\lambda$ with ordinary bipartition label $\lambda$:
\begin{equation}\label{eq:BJprime}
 K\otimes_\Aa S_\lambda\simeq V_\lambda.
\end{equation}
The generic type $B$ algebra is split semisimple with these labels, and augmentation in characteristic zero gives the Tits deformation bijection with $\operatorname{Irr}(W_n)$; see \cite[Theorems~7.4.6 and 10.1.5]{GeckPfeiffer} and \cite[\S1]{BonnafeJacon}. Indeed, the subgroup generated by $a,b$ is free abelian of rank at most two. If it has rank two, its group ring is the universal two-parameter Laurent ring. If it has rank one, its group ring is a one-variable Laurent ring and the parameters are monomials in its generator. In both cases the type $B$ generic semisimplicity and labelling theorem applies; the ordinary group algebra at augmentation is split semisimple in characteristic zero. The associated decomposition map sends each generic simple class to its correspondingly labelled ordinary simple class. Consequently the generic class of an $\Aa$-free module is determined by its ordinary augmented character. For general ordered $\Gamma$, one can work over the subgroup generated by $a,b$ and extend scalars, since all KL coefficients belong to the group ring of that subgroup by uniqueness of the bar-invariant triangular basis. These statements concern different conjectures from the semicontinuity conjectures of \cite{BonnafeSemi}. They also differ from the stronger two-sided order equivalence in \cite[Conjecture~A(c$^+$)]{BonnafeJacon}, whose converse implication is disproved in \cite[Remark~5.1]{TangDomino}.

For positive integral weights in a noncritical chamber,
(H1)--(H3) identify the distinguished involution of the recording
fibre of $T$ of shape $\lambda$ as $d_T=w(T,T)$, and $\epsilon_{T,T}=n_{d_T}$. Indeed the identity of $J$ is $\sum_d n_d j_d$ and the matrix units of (H3) have diagonal $\epsilon_{T,T}$. The leading matrices in (H3) are the balanced leading matrices at $v=+\infty$, as in \cite[\S4 and Proposition~4.13]{TangP}; write $\mathbf a(\lambda)$ for the common value of $\mathbf a$ on the shape cell (P4). If $E$ is the generic $C^+$ label of shape $\lambda$, its common leading exponent is $A(E)=\mathbf a(\lambda)$, and
\[
 \lim_{v\to+\infty}v^{-A(E)}\operatorname{tr}_{E}(T_{d_T})=n_{d_T}.
\]
The same limit holds with $C_{d_T}$ since the strictly negative triangular terms vanish in the scaled balanced matrices. Write $s_E$ for the Schur element of a generic irreducible character $E$, determined by the decomposition $\tau=\sum_E s_E^{-1}E$ over the fraction field. The generic central idempotent for $E$ is $s_E^{-1}\sum_{w\in W_n} E(T_{w^{-1}})T_w$, since $T_{w^{-1}}$ is trace-dual to $T_w$ \cite{GeckPfeiffer}. The characters take Laurent-polynomial values (they are traces of integral generic modules). The generic Schur elements of type $B$ at positive integral weights have finite nonzero zeros only at roots of unity (the Schur product formula used in \cite[proof of Lemma~4.8]{TangP}). Away from these zeros the generic central projectors are regular. For $v>0$ the standard trace inner product $\langle h,k\rangle=\tau(hk^*)$, with complex conjugation on coefficients in the second variable, is positive definite: the standard basis is orthonormal. It gives the invariant Hermitian form on the regular module and the induced quotient forms on coordinate subquotients. The Gram matrix of the KL basis tends to the identity at infinity by its triangularity.

We also use the strongly KL-admissible extension theorem \cite[Theorem~6.2]{BGVogan}: a map on a standard parabolic taking left cells to left cells by a based module isomorphism and preserving right cells extends, by $xu\mapsto x\delta(u)$ for the minimal coset representative $x$ and parabolic factor $u$, to such a map on the full group. The ordinary right $A_2$ stars are such maps. For adjacent $s_i,s_{i+1}$ acting on the word positions, their domain and effect on the recording tableau are the tableau Vogan rule \cite[\S2.3.1, Lemma~2.31 and Corollary~2.32 in \href{https://arxiv.org/abs/0803.1148v3}{arXiv:0803.1148v3}]{Taskin}; they preserve the insertion tableau. We use the case in which domino $i+1$ is below domino $i$, domino $i+2$ is strictly to the right of domino $i$, and the last two dominoes meet at most at a point. The operation interchanges the labels $i+1,i+2$. The analogous statement after transposition follows by negating the signed word, which exchanges the two right descent conditions. The parabolic extension theorem also applies to the $C^+$ convention by its relative basis construction.

For the dominance proof we need the local comparison from \cite[\S4.2, Lemmas~4.6--4.8]{TangP}, in its original $C^+$ lattice convention. We record the precise consequences used here. For positive integral weights, at every root of unity $\zeta$ choose a positive real $\xi$ with $\exp(2\pi\mathrm i\xi)=\zeta$ and use the complete local ring $\mathcal R=\CC[[u]]$, $v=\exp(2\pi\mathrm i(\xi+u))$. This is the completion of $\CC[v,v^{-1}]$ at $\zeta$. Use the rational Cherednik category $\mathcal O$ of \cite{GGOR} (the category of modules finitely generated over $\CC[\mathfrak h]$, with locally nilpotent action of $\mathfrak h$, for the reflection representation $\mathfrak h$ of $W_n$) and its highest-weight deformation over $\mathcal R$, in the normalization of \cite[\S4.2]{TangP}. The type $B$ parameters in the notation of \cite{DunklGriffeth} are $c_0=-2a(\xi+u)$, $d_0=-2b(\xi+u)$ and $d_1=2b(\xi+u)$. The split highest-weight deformation $\mathcal O_\mathcal R$ has free standard objects $\Delta_\mathcal R(U)$ indexed by ordinary bipartitions $U$; its special fibre has standards $\Delta(U)$ with simple heads $L(U)$. Here the standards are the modules induced from the irreducible $W_n$-modules with the locally nilpotent polynomial generators acting by zero. We use the finite free split quasi-hereditary algebra model of this highest-weight category, with split semisimple generic fibre, as in \cite{Rouquier,TangP}. In the special fibre the projective cover $P(U)$ of $L(U)$ has a standard quotient $\Delta(U)$, whose kernel has a standard filtration with multiplicities $[P(U):\Delta(V)]$ for $V\ne U$. BGG reciprocity, using the duality fixing simple labels, gives $[P(U):\Delta(V)]=[\Delta(V):L(U)]$. The exact Knizhnik--Zamolodchikov functor $\operatorname{KZ}_\mathcal R$ to Hecke modules is represented by the KZ projective $P_{\rm KZ}$; its twist by the automorphism $\dagger$ is denoted by $F_\mathcal R$. We use these two assertions from the comparison:
\begin{enumerate}
\item[(L1)] If $L(U')$ occurs in $\Delta(U)$, there is a matching of the boxes of $U$ with those of $U'$ for which the charged contents weakly increase. For $U=(\alpha,\beta)$, number the components zero and one in that order. The charged content of a box in row $i$, column $j$ is $j-i+b/a$ in component zero and $j-i$ in component one. This is the necessary generalized-weight condition of \cite[Theorem~1.3]{DunklGriffeth} in the form used in \cite[proof of Lemma~4.6]{TangP}.
\item[(L2)] In a positive integral noncritical chamber, a two-consecutive-cell subquotient of a coordinate left-cell filtration of the regular Hecke module, completed at $\zeta$, lifts as a short exact sequence of standards under the exact functor $F_\mathcal R=(\operatorname{KZ}_\mathcal R)^\dagger$. A cell of generic $C^+$ label $E$ corresponds to $\Delta_\mathcal R(E\otimes\operatorname{sgn})$. This is \cite[Lemma~4.1]{ZhangOrder}, using the recognition of \cite[Lemma~4.7]{TangP} and the two-cell lifting argument on pp.~27--29 of the proof of its Lemma~4.8.
\end{enumerate}
The lift in (L2) concerns the original coordinate extension,
including its maps. It uses the enlarged projective cover in
\cite[\S4.2, pp.~27--29]{TangP}. For this use, exactness on a
coordinate flag follows from the fact that the positive
$T_s$-eigenspace is spanned by precisely the coordinates with
left descent $s$ for every simple $s$. This follows from the
multiplication formula and the fact that
$v^{L(s)}+v^{-L(s)}$ is nonzero in the domain. Conjugating by
$\dagger$ accounts for the sign in (L2).

For the relation between node matchings and partial sums of
symbols see \cite[\S\S5.5--5.6]{CGG}. In (L1) we retain each
content comparison, since a single inequality of $\mathbf a$-values
would lose the partial sums.

We also use the following consequence of the Laurent projector
argument \cite[proof of Lemma~4.8, p.~29]{TangP}, in the form
\cite[Lemma~4.2]{ZhangOrder}. Take consecutive factors with
distinct simple generic labels in such a $C^+$ flag over
$\CC[v,v^{-1}]$. If the extension splits over the completion at
every root of unity and all nonzero Schur roots are roots of unity,
the other coordinates in the two-factor subquotient span a stable
complement to the lower factor. The two factors can then be
interchanged in the coordinate filtration.

\subsection{Zero weights and type \texorpdfstring{$D$}{D} operators}
For the zero-weight structure, put $K=W_I$, where $I$ consists of the zero-weight generators, and let $N$ be generated by the $K$-conjugates of the other simple reflections. Bonnaf\'e \cite[Proposition~2.10 and Corollaries~2.13--2.14]{BonnafeSemi} proves the decomposition $W=K\ltimes N$ with its induced Coxeter structure on $N$, identifies the cells as $K\Gamma_L$, $\Gamma_R K$, or $K\Gamma_{LR}K$, and gives
\begin{equation}\label{eq:indzero}
 M_{K\Gamma_L}\cong\operatorname{Ind}_{N}^{W} M_{\Gamma_L}
\end{equation}
for the augmented left cell lattices. In type $B_n$, the two cases $(a=0,b>0)$ and $(b=0,a>0)$ have $(K,N)=(\mathfrak S_n,(C_2)^n)$ and $(\langle t\rangle,W(D_n))$, respectively. The latter subgroup consists of even signed permutations and has simple generators $t s_1t,s_1,s_2,\ldots,s_{n-1}$. The symbol $C_2$ denotes the cyclic group of order two. Sign reversal of any simple-reflection conjugacy class of weights preserves the cell relations and changes the augmented representations by the corresponding one-dimensional twist \cite[\S2.D]{BonnafeSemi}. The same twist is used for a chamber and for its incident boundary.

\subsection{The local fork operators and their transport}\label{subsec:forkops}
Write $c=s_2$ for the centre of the standard $D_4$ fork and choose any ordering $\beta,\gamma,\delta$ of its three leaves $ts_1t,s_1,s_3$. For an element $w$, write $D_F(w)$ for its left descent set restricted to these four reflections. For adjacent simple reflections $p,q$ with $m(p,q)=3$, the single-descent domain consists of those $w$ for which precisely one of $p,q$ belongs to $\mathcal L(w)$. Write $\sigma_{p,q}^{L}(w)$ for the left $A_2$ star, namely the unique element of this domain among $pw,qw$ for a given $w$ in the domain; the star preserves left cells if the two weights agree and are positive \cite[\S8]{LusztigBook}. In the following table all stars indicated are defined by the descent condition in the same row. This is a restatement in simple-reflection notation of \cite[Definitions~4.4.1--4.4.3]{PMG}.
\[
\begin{array}{c|c|l}
\toprule
\text{type}& D_F(w)&\text{additional condition}\\
\midrule
 A_\beta&\{\beta,c\}&\sigma^L_{\gamma,c}w\ne\sigma^L_{\delta,c}w\\
 B_\beta&\{\gamma,\delta\}&\sigma^L_{c,\gamma}w\ne\sigma^L_{c,\delta}w\\
 C&\{\beta,\gamma,\delta\}&\sigma^L_{c,\beta}w=\sigma^L_{c,\gamma}w=\sigma^L_{c,\delta}w\\
 D&\{c\}&\sigma^L_{\beta,c}w=\sigma^L_{\gamma,c}w=\sigma^L_{\delta,c}w\\
\bottomrule
\end{array}
\]
Define the four multivalued maps by source and target types $A_\beta\to D$, $D\to A_\beta$, $B_\beta\to C$, $C\to B_\beta$. In each case retain exactly those elements of
\[
 \{\beta w,c\gamma\delta w,c\delta c w,c\gamma c w\}
\]
that have the stated target type; outside the source type the map is undefined. No test on letters outside the fork appears in these descriptions. The parity restriction in the type $D$ generation theorem is the even signed permutation condition, and each displayed multiplier lies in that even subgroup.
\subsection{Index-two restriction and induction}

For the subgroup $D=W(D_n)$ of $W_n$, the index-two Clifford rules used with the type $D$ character theorem are as follows. Write $E^{\alpha,\beta}$ for the irreducible $W_n$-module indexed by the ordered bipartition $(\alpha,\beta)$. For $\alpha\ne\beta$ the two ordered bipartitions $(\alpha,\beta),(\beta,\alpha)$ restrict to one and the same irreducible $F^{\{\alpha,\beta\}}$ of $D$, and
\[
 \operatorname{Ind}_D^{W_n}F^{\{\alpha,\beta\}}=E^{\alpha,\beta}\oplus E^{\beta,\alpha}.
\]
If $\alpha=\beta$, the representation restricts as the sum of the two split irreducibles $F^{\alpha,+}$ and $F^{\alpha,-}$, and either induces back to $E^{\alpha,\alpha}$. These statements follow from Clifford theory for the index-two inclusion \cite{Serre,GeckPfeiffer} and the effect of the nontrivial character of $W_n/D$, which exchanges the two components of the bipartition.

\subsection{The type \texorpdfstring{$D$}{D} boundary description}

For the small-positive axis distinguish the two fixed-square conventions: the type $D$ open cycles on empty-core tableaux keep squares of even coordinate sum fixed (including the northwest square), whereas the rank-zero-to-rank-one moves above keep squares of odd coordinate sum fixed. In Garfinkle's grid terminology the four classes of squares have parities
\[
\begin{array}{c|cc}
 &j\text{ odd}&j\text{ even}\\\hline
 i\text{ odd}&Y&X\\
 i\text{ even}&W&Z
\end{array}
\]
for type $D$. A shape is special in this grid when it has no removable square of type $X$ and no addable square of type $W$. Write $\operatorname{sp}_D(T)$ for the tableau obtained by moving through the open cycles at the occupied $X$-corners. It is the unique tableau of special shape in its open-cycle class, by \cite[Definitions~1.5.5--1.5.6, 1.5.34 and Proposition~1.5.38]{GarfinkleI}.

\begin{lemma}[Type $D$ boundary dictionary]\label{lem:Ddictionary}
For $n\geq4$, the following statements hold.
\begin{enumerate}
\item On $D=W(D_n)$ the equal-parameter KL left-cell relation is equality of $\operatorname{sp}_D(Q^0(w))$. For a $D$-left cell $\Gamma$, its union $\Gamma\sqcup t\Gamma$ in $W_n$ is the full fibre of this special recording tableau.
\item The recording tableaux in that fibre form one type $D$ open-cycle class, with distinct shapes. In the usual unordered two-quotient convention, the constituents of the $C^-$ character of $\Gamma$ are precisely those given by the shape list, with multiplicity one. For a nonsingleton class the labels are nonsplit and each unordered label occurs twice in the shape list. The singleton case uses the usual numeral on a very even partition; the induced character is independent of that numeral.
\item Every $D$-left cell is connected by the ordinary left $A_2$ stars and the four multivalued left operators on $D_4$ forks of Section~\ref{subsec:forkops}.
\end{enumerate}
\end{lemma}
\begin{proof}
We first fix the conversion between group elements and signed matchings. In Garfinkle's notation \cite[Definitions~1.1.3, 1.2.5, 1.2.7 and Proposition~1.2.8]{GarfinkleI}, $\delta(w)=\{(i,|w(i)|,\operatorname{sgn}(w(i))):1\leq i\leq n\}$. Use instead
\[
 \gamma_w=\delta(w^{-1})
 =\{(|w(i)|,i,\operatorname{sgn}(w(i))):1\leq i\leq n\}.
\]
The correspondence described by the equivalent algorithms in \cite[Definitions~1.2.1, 1.2.7 and Proposition~1.2.8]{GarfinkleI} reads triples in increasing order of their second coordinate, inserts the signed first coordinate by domino bumping, and records the added domino with the second-coordinate label. Writing $A$ for this correspondence, we have $A(\gamma_w)=(P^0(w),Q^0(w))$, consistently with the signed-triple convention of \cite[Section~2.1]{PietrahoRelation}, and $A(\delta(w))=(Q^0(w),P^0(w))$ by \cite[Proposition~1.2.3]{GarfinkleI}, equivalently \eqref{eq:inverse}. The type $D$ grid of \cite[Definitions~1.5.1--1.5.4]{GarfinkleI} has its northwest square of type $Y$ and its fixed squares of types $Y,Z$, exactly the squares with even coordinate sum. The special representative is the one from its Definition~1.5.34.

McGovern's left tableau $T_L(w)$ is the first tableau of $A(\delta(w))$, hence $Q^0(w)$ in the word convention. The equivalence between primitive-ideal and KL left-cell relations at a regular dominant infinitesimal character is stated in \cite[p.~77]{McGovernD}; the type $D$ special-tableau classification is recalled on p.~85. The first-coordinate sign change $c$ in the proof of \cite[Lemma~3.1]{McGovernD} is exactly $t$, acting by left multiplication on the group element. That proof gives $\operatorname{sp}_D(Q^0(tw))=\operatorname{sp}_D(Q^0(w))$ for every even signed permutation $w$. This identifies the full special-recording fibre on the even subgroup with a KL left cell, and its odd part with the left $t$-translate of that cell. This proves (1).

Independent open-cycle moves on the invariant tableau give its whole class by \cite[Proposition~1.5.38]{GarfinkleI}. The boundary endpoints of distinct open cycles are disjoint, so distinct choices of cycles give distinct shapes. For (2), the character formula of \cite[Theorem~3.2, p.~87]{McGovernD} (see also the corrections in \cite{McGovernErrata}) gives precisely the constituents arising from the shape list, counted twice as unordered labels in a nonsingleton class. Multiplicity one is the classical symbol description \cite[Theorem~2.12, p.~83]{McGovernD}. A very even partition has all its positive row lengths even and in blocks of even multiplicity. At each removable corner the row index is even, and at each addable corner the row index is odd; in both cases the corner has even coordinate sum and is fixed in the $D$ grid. Thus a very even shape has no open cycles and occurs only in a singleton class, with the split numeral. If a singleton shape had unequal quotient components $(\alpha,\beta)$, the character formula would supply a nonsplit constituent of dimension $\dim E^{\alpha,\beta}$ upon restriction from $W_n$ to $D$. By (1) the union $\Gamma\sqcup t\Gamma$ would be one rank-zero recording fibre; the noncritical labelled cell theorem gives $2|\Gamma|=\dim E^{\alpha,\beta}$, contradicting the dimension of that constituent. Thus the singleton case necessarily uses a split label. The symbol construction of \cite[p.~80]{McGovernD} separates the beta numbers into even and odd runners, divides by two after removal of parity, and subtracts the runner staircases. These are precisely the two quotient partitions of \eqref{eq:quotient}; a change of padding length by one exchanges the runners and leaves the unordered label unchanged. Only the existence of one of the split labels is needed in the singleton case, since both induce to the same $B_n$ representation.

For (3) write a simple reflection in the $D_n$ system as $s$. Acting by $s$ on the values of the word $w$ relabels the first signed coordinate of $\gamma_w$, leaving its second coordinate unchanged. In particular,
\[
 \gamma_{sw}=\delta(w^{-1}s)=s\gamma_w .
\]
For $ts_1t$ this relabeling interchanges the first two absolute values and changes both signs, as in \cite[Remark~4.1.2 and Remark after~4.4.2]{PMG}. The left descent tests on $\gamma_w$ are exactly the left descents of $w$: by the first remark after Definition~4.3.2 in \cite{PMG}, $\tau^L(\delta(w^{-1}))=\tau^R(w^{-1})=\tau^L(w)$. For any product $g$ of the fork generators the first-coordinate action similarly sends $\gamma_w$ to $\gamma_{gw}$. This proves equality of domains and outputs for the ordinary stars and all four multivalued group operators; see also the remark after Definition~4.4.3 in \cite{PMG}, which interchanges left and right under $\delta$ itself. Using $\delta(w^{-1})$, rather than $\delta(w)$, is what keeps the left operators on the group and on $A(\gamma_w)$ aligned.

The even subgroup corresponds precisely to tableau pairs with total vertical-domino count zero modulo four, by \cite[Corollaries~4.1.4--4.1.6]{PMG}. For two elements of the left cell in (1), the second tableaux of $A(\gamma_w)$ have the same special representative. Apply \cite[Theorem~4.5.2]{PMG}, which connects pairs with these two invariants by its left tableau operators. The equivariance for ordinary stars and for the fork operators is given by \cite[Theorem~4.3.8 and Proposition~4.4.11]{PMG} (with the ordinary adjacent-root equivariance recalled after Theorem~4.3.8). The preceding formulas translate every such step back to the group left operators of Section~\ref{subsec:forkops}; they preserve even sign parity. Conversely, these operators preserve the special second tableau, by the converse to \cite[Theorem~4.5.2]{PMG} used in \cite[proof of Theorem~4.7.1]{PMG}. Thus on the even subgroup every individual output belongs to the same $D_n$ left cell as its input. This proves (3) directly from the classical KL classification and transitivity.
\end{proof}

For $n=2$ we use Bonnaf\'e's dihedral theorem
\cite[Proposition~5.1]{BonnafeSemi}. For $n=3$ the chain of
simple reflections $s_1,s_2,ts_1t$ identifies $W(D_3)$ with
$\mathfrak S_4$. In equal-parameter type $A$, left cells are
ordinary Robinson--Schensted recording fibres, are generated by
left $A_2$ stars and afford irreducible characters
\cite[\S5]{KL}, \cite[Theorem~5.4, Proposition~5.5 and
Corollary~5.6]{GeckMurphy}. Here we use inversion to pass from
the right stars to the left ones. For $\mathfrak S_4$ the
irreducibles are distinguished by their degree and the trace of
a transposition $s$ \cite{Sagan}. In ordinary partition labels the
values are
\[
\begin{array}{c|rrrrr}
 \lambda &(4)&(3,1)&(2,2)&(2,1,1)&(1^4)\\ \hline
 \chi^\lambda(1)&1&3&2&3&1\\
 \chi^\lambda(s)&1&1&0&-1&-1
\end{array}
\]
Indeed the permutation character on four letters minus the trivial
character gives the second column, and the permutation character
on the three pairings minus the trivial character gives the third.
The last two columns are obtained by sign twist. We also use
$\sim_{LR}=\sim_L\vee\sim_R$ in equal-parameter type $D$.

\subsection{Paths for the empty core}\label{subsec:rankzeropaths}
In the type $D$ grid, the path description of
\cite[Lemmas~4.3 and~4.5]{ZhangMolecules} takes the following form.
At each step of a rank-zero tableau $T$ of $n$ dominoes, place beads
at $\lambda_i-i$ for all $i\ge1$, where $\lambda$ is the current
shape. Write $B_j$ for the number of beads in the block
$\{2j,2j+1\}$. Initially $B_j^\circ=2$ for $j<0$ and
$B_j^\circ=0$ otherwise. The color of a singly occupied block is
the parity of its bead. If $q=2j+e$, $e\in\{0,1\}$, is the greater
of the two contents (column minus row) of a new domino, its bead
moves from $q-2$ to $q$. Thus the word of greater contents
determines $T$.

Draw an end at each singly occupied block, following the evolution
of $T$ upwards. Continue the unaffected ends vertically. At a
move from block $j-1$ to $j$, connect the two affected ends.
The possibilities for the pair of counts are
\[
\begin{array}{c|c|l}
\text{before}&\text{after}&\text{connection}\\ \hline
(2,0)&(1,1)&\text{create a pair}\\
(1,0)&(0,1)&\text{move the end to the right}\\
(2,1)&(1,2)&\text{move the end to the left}\\
(1,1)&(0,2)&\text{join the two old ends}.
\end{array}
\]
The paths give a noncrossing perfect matching $M_T$ of the terminal
single blocks, with opposite colors on each arc. Closed paths have
no terminal ends. The open paths are precisely the open cycles in
the type $D$ grid. Moving through any of them complements the
runner of each of its bead moves and both terminal colors. This
preserves all block counts and the matching. In particular,
reversing all arcs exchanges the two quotient components, since
empty and full blocks are unaffected by exchanging runners.
The finite padding in \eqref{eq:quotient} can interchange the
names of the two runners, with the same effect on this assertion.

For $G_0(w^{-1})=(T,U)=(Q^0(w),P^0(w))$, multiplication
$w\mapsto tw$ negates the first letter of the inverse word.
Superpose $M_T$ and $M_U$, keeping a common arc twice. If the
first edge of $U$ is on an open path, the associated alternating
circuit prescribes the paths to reverse in both tableaux. If the
edge is on a closed path, $T$ is unchanged
\cite[Lemma~4.6]{ZhangMolecules}. An arc is \emph{outer} if no
other arc surrounds it. Given any outer arc of $M_U$, one can
choose a tableau of the same shape and matching as $U$ whose
first edge lies on that arc
\cite[Lemma~4.8 and Proposition~6.3]{ZhangMolecules}.

If $2h$ terminal blocks are single, then
\[
 n=\sum_{j\in\ZZ}j(B_j-B_j^\circ)\ \ge\ h^2 .
\]
Each move increases the sum by one. Sorting the counts into
nonincreasing order minimizes the sum, strictly unless already
sorted. Conservation of the number of beads on a finite interval
containing all changes puts the $2h$ single blocks at
$-h,\ldots,h-1$ in the minimum, with the other counts unchanged.
This gives the bound and its equality case
\cite[proof of Theorem~9.4]{ZhangMolecules}.

\subsection{Parabolic coordinate transport}\label{subsec:voganprelim}

Write $w=xu$ with $u=\operatorname{pr}_I(w)\in W_I$
and $x$ the shortest element of $wW_I$. Left-cell equivalence of
two elements implies left-cell equivalence of their factors $u$.
Indeed the set of products of minimal representatives with a fixed
parabolic left cell is a union of left cells
\cite[Theorem~3.6, arXiv v2]{GeckRelative}. Inversion gives the
right-handed assertion. For applications of this induction of
cells see also \cite{GeckHalls}.

In the other direction let $z$ be shortest in $W_Iz$.
If $x,x'\in W_I$ belong to one parabolic left cell, then $xz$ and
$x'z$ belong to one ambient left cell. More precisely, the
preorder generated using just the multipliers from $I$ on this
coset is the parabolic preorder transported by $x\mapsto xz$
\cite[Lemma~4.3, arXiv v2]{GeckRelative}. For $z=1$ the two
statements give equality of the restricted and intrinsic cell
relations.

For asymptotic type $B$ with $a,b>0$ and $b>(n-1)a$, signed Robinson--Schensted insertion splits the positive letters and the absolute values of the negative letters into two ordinary insertions, recording each with its actual position labels. In the Bonnaf\'e--Jacon convention we transpose the second component of each resulting bitableau and denote the pair by $P_B,Q_B$. This transposition makes the labels agree with $\widetilde q_r$ for $r\ge n-1$, by \cite[Remark~3.7]{BonnafeJacon}. The left and right cells are the recording and insertion bitableau fibres, and the two-sided cells are the bitableau shape fibres \cite{BI,BonnafeAsym}. In the untransposed convention of \cite[Proposition~5.4]{GIa}, the asymptotic preorder implies dominance after transposing the second component; in our convention it therefore implies $\unlhd_\infty$. For the integral comparison with Specht modules in the
asymptotic range see \cite[Theorem~3.6]{GIP}. The original basis
is cellular in this order by \cite[Corollary~6.4]{GeckRelative} and the comparison of orders in \cite[Remark~3.2]{BonnafeJacon}.
\subsection{Finite sign-preserving specialization}

\begin{lemma}[Finite sign-preserving specialization]\label{lem:specialize}
Let $G$ be the subgroup of a totally ordered abelian group generated by finitely many elements. Given a finite subset $F\subset G_{>0}$, there is a homomorphism $\phi:G\to\ZZ$ with $\phi(f)>0$ for every $f\in F$.
\end{lemma}
\begin{proof}
If $F=\varnothing$, take $\phi=0$. Otherwise apply
\cite[Lemma~4.1]{TangDomino}.
\end{proof}
For the application to KL data we use the finite-support argument
of \cite[Lemma~4.2]{TangDomino}. One retains the signs of the
nonleading triangular exponents and the nonzero differences of
exponents in each coefficient under comparison. The first condition
preserves the bar-invariant triangular basis. The second prevents
cancellation of distinct monomials. We specify the additional
coefficients and wall forms needed at each application.
\section{Triangular bases and coordinate filtration transfer}\label{sec:lattices}

The transition from character semicontinuity to integral semicontinuity is not automatic. We prove a coordinate transfer theorem over an arbitrary integral domain. In particular, its proof does not require a principal ideal domain, or isomorphisms between the integral lattices of distinct fine left cells.

\subsection{Intersection of triangular spans}

Let $R$ be an integral domain, let $K$ be a field containing its fraction field, and let $H=\bigoplus_{w\in\Omega}Re_w$ for a finite totally ordered set $\Omega$. A basis $a_w$ is unitriangular if $a_w-e_w\in\sum_{u<w}Re_u$. For a submodule $D\subseteq H$, write $D_K=K\otimes_R D\subseteq H_K$.

\begin{lemma}[Intersection of triangular spans]\label{lem:triangular}
Let $a_w,b_w$ be two unitriangular bases of $H$, and take $I=\sum_{w\in A}Ra_w$, $J=\sum_{w\in B}Rb_w$ for subsets $A,B\subseteq\Omega$. If
\begin{equation}\label{eq:intersection-rank}
 \dim_K(I_K\cap J_K)=|A\cap B|,
\end{equation}
then $I+J$ and $I\cap J$ have unitriangular bases with leading index sets $A\cup B$ and $A\cap B$, respectively. Both are $R$-direct summands of $H$ with free complements.
\end{lemma}
\begin{proof}
For $w\in A\cup B$ choose $d_w=a_w$ if $w\in A$ and $d_w=b_w$ otherwise. Together with the $e_w$ outside $A\cup B$, these form a unitriangular basis of $H$. Let $D$ be the span of the $d_w$. Dimension counting using \eqref{eq:intersection-rank} gives $D_K=I_K+J_K$. Since $D$ is a coordinate summand of a basis of $H$, we have $H\cap D_K=D$. The inclusions $D\subseteq I+J\subseteq H\cap D_K$ yield $I+J=D$.

For each $w\in A\cap B$, expand $a_w-b_w$ in the $d$-basis of $D$. All indices in that expansion are smaller than $w$. Separate its terms according to whether the chosen $d$-vector belongs to the $a$-family or the $b$-family, obtaining $a_w-b_w=i_w+j_w$, where $i_w\in I$, $j_w\in J$ have support strictly below $w$. Thus $c_w=a_w-i_w=b_w+j_w$ belongs to $I\cap J$ and has leading term $e_w$. The $c_w$ together with the $e_w$ outside $A\cap B$ form a unitriangular basis of $H$. Their partial span $D'$ is a direct summand with free complement and satisfies $D'_K=I_K\cap J_K$ by dimension counting. Consequently $I\cap J=D'$.
\end{proof}

\begin{example}
With $\Omega=\{1,2,3\}$, let $a_w=e_w$ and $b_1=e_1$, $b_2=e_2+2e_1$, $b_3=e_3+e_2$. For $A=\{1,3\}$ and $B=\{2,3\}$, the intersection is generated by $e_3-2e_1=b_3-b_2$, and the sum is all of $H$. The shared leading index is $3$. Over $\ZZ$, without the dimension condition, the two spans generated by $e_2$ and $e_2+2e_1$ are individually direct summands but their sum has index two.
\end{example}

\subsection{The transfer theorem}

Suppose now that $H$ is a finite free $R$-algebra. The bases $a$ and $b$ are indexed by the same ordered set and equipped with coarse ($X$) and fine ($Y$) left, right, and two-sided preorders. Assume their coordinate lower sets span ideals on the appropriate sides, and that each two-sided preorder extends both one-sided preorders. Assume also that an $R$-linear algebra anti-involution $*$ permutes both bases by the same index involution, exchanges left and right preorders, and preserves each two-sided cell. For either basis the cell module $M_C$ is the quotient of its weak lower ideal by its strict lower ideal; these quotients are $R$-free. For a finite-dimensional $K$-algebra $H_K$, the Grothendieck group $K_0(H_K\text{-mod})$ is generated by the classes of finite-dimensional left modules, with the relation $[M]=[M']+[M'']$ for each short exact sequence $0\to M'\to M\to M''\to0$.

\begin{theorem}[Rank criterion for coordinate filtration transfer]\label{thm:ranktransfer}
Assume that each fine cell partition refines the corresponding coarse partition and that distinct fine left cells in one fine two-sided cell are incomparable in the fine left order. Choose a linear extension $\mathfrak d_1,\ldots,\mathfrak d_N$ of the fine two-sided cell order, smaller cells first, and put
\[
 S_j=\bigcup_{k\leq j}\mathfrak d_k,\qquad
 J_j=\sum_{w\in S_j}Rb_w,\qquad J_0=0.
\]
For each coarse left-preorder lower set $A$, let $I_A=\sum_{w\in A}Ra_w$. Suppose that, for every such $A$ and $j$,
\begin{equation}\label{eq:rankequality}
 \dim_K((I_A)_K\cap(J_j)_K)=|A\cap S_j|.
\end{equation}
Then the left, right and two-sided coarse cell quotients admit the filtrations \eqref{eq:semiB} by successive fine two-sided-cell layers. Their sections and intersection formulas commute with arbitrary scalar extension of $R$. Each nonzero two-sided section is the corresponding fine two-sided cell quotient as a bimodule and as a possibly nonunital algebra with involution.
\end{theorem}
\begin{proof}
The $J_j$ are two-sided ideals. By incomparability, the layer $L_j=J_j/J_{j-1}$ has the actual coordinate direct sum of left $H$-modules
\begin{equation}\label{eq:layer}
 L_j=\bigoplus_{D\subseteq\mathfrak d_j,\ D\text{ a fine left cell}} M_D^Y .
\end{equation}
Each summand is the span of the images of precisely those $b_w$ with $w\in D$. A coarse left lower set is a union of fine left cells, by refinement.

Lemma~\ref{lem:triangular} therefore gives a unitriangular basis of $I_A\cap J_j$ with leading indices $A\cap S_j$. Its vectors are also unitriangular with respect to the $b$-basis, since the change between two unitriangular bases is unitriangular.

Put
\begin{equation}\label{eq:projlayer}
 P_j(A)=((I_A\cap J_j)+J_{j-1})/J_{j-1}\subseteq L_j.
\end{equation}
Denote by $L_j(A)$ the coordinate sum in \eqref{eq:layer} over $D\subseteq A$, and let $\pi_A:L_j\to L_j(A)$ be its coordinate projection. This is an $H$-module map. For every leading index $w\in A\cap\mathfrak d_j$, project the corresponding intersection basis vector first into $L_j$, then via $\pi_A$. Its image has leading index $w$ with coefficient one, and all its other coordinates have smaller indices in $A\cap\mathfrak d_j$. These images form a unitriangular basis of $L_j(A)$. Hence $\pi_A:P_j(A)\to L_j(A)$ is surjective. Equation \eqref{eq:rankequality} gives $\dim_K P_j(A)_K=|A\cap\mathfrak d_j|=\dim_K L_j(A)_K$, because the kernel of the map from $I_A\cap J_j$ to $L_j$ is $I_A\cap J_{j-1}$. Thus the kernel of $\pi_A$ is torsion, and it is zero because $P_j(A)$ is a submodule of the free module $L_j$. We have proved
\begin{equation}\label{eq:projectioniso}
 \pi_A:P_j(A)\xrightarrow{\sim}L_j(A)
\end{equation}
as integral left modules. This is the step that avoids any assertion about the isomorphism types of homogeneous integral lattices.

For a coarse left cell $C$, write $A^+,A^-$ for its weak and strict lower sets, and $I^\pm=I_{A^\pm}$. Filter $M_C^X=I^+/I^-$ by
\begin{equation}\label{eq:transferflag}
 F_j=((I^+\cap J_j)+I^-)/I^- .
\end{equation}
The kernel of the natural map $I^+\cap J_j\to F_j/F_{j-1}$ is $(I^+\cap J_{j-1})+(I^-\cap J_j)$, so $F_j/F_{j-1}\cong P_j(A^+)/P_j(A^-)$. Set $U=L_j(A^-)$ and $V=L_j(A^+\setminus A^-)$. Under \eqref{eq:projectioniso} for $A^+$, the image of $P_j(A^-)$ is the graph of an $H$-linear map $f:U\to V$: indeed, its projection to $U$ is precisely the isomorphism \eqref{eq:projectioniso} for $A^-$. The map $(u,v)\mapsto v-f(u)$ identifies the graph quotient with $V$. Consequently
\begin{equation}\label{eq:transferquotient}
 F_j/F_{j-1}\cong\bigoplus_{\substack{D\subseteq C\text{ a }Y\text{-left cell}\\D\subseteq\mathfrak d_j}}M_D^Y .
\end{equation}
If $C$ contains at most one fine left cell from each fine two-sided cell, every nonzero layer has a single summand. The involution gives the right-cell assertion.

If $C$ is a coarse two-sided cell, its weak and strict lower sets are unions of whole fine two-sided cells. Hence $L_j(A^\pm)$ is either zero or all of $L_j$, and \eqref{eq:projectioniso} implies $P_j(A^\pm)=0$ or $L_j$, respectively. In the nonzero case $\mathfrak d_j\subseteq C$, the natural map from $I^+\cap J_j$ onto $L_j$ has kernel $(I^+\cap J_{j-1})+(I^-\cap J_j)$. This identifies the section with $L_j$ by maps induced by inclusions and quotient maps of two-sided ideals, hence respects multiplication and $*$. The layer order extends the requisite one-sided or two-sided order.

Every section is $R$-free, so all the short exact sequences in the resulting filtration split as $R$-module sequences. In fact the intersection construction itself commutes with arbitrary base change: by Lemma~\ref{lem:triangular}, both $I_A+J_j$ and $I_A\cap J_j$ are free direct summands of $H$. The split $R$-module exact sequence
\[
 0\longrightarrow I_A\cap J_j\longrightarrow I_A\oplus J_j
 \longrightarrow I_A+J_j\longrightarrow0
\]
computes the intersection also after scalar extension. The same lemma applied to $I^+\cap J_j$ and $I^-$, using their unitriangular leading index sets $A^+\cap S_j$ and $A^-$ and the intersection rank $|A^-\cap S_j|$, gives free direct summands for their sum and intersection. Thus \eqref{eq:transferflag} commutes with scalar extension as well. Delete the zero layers to obtain the claimed filtrations.
\end{proof}

\begin{theorem}[Coordinate filtration transfer]\label{thm:transfer}
Assume the refinement and incomparability conditions of Theorem~\ref{thm:ranktransfer}. Suppose, in addition, that $H_K$ is split semisimple, that the fine two-sided cells are in bijection with the simple $H_K$-modules $E_j$, and that each fine left cell in $\mathfrak d_j$ affords $E_j$ over $K$. Assume that for every coarse left cell $C$,
\begin{equation}\label{eq:kzerotransfer}
 [(M_C^X)_K]=
 \sum_{\substack{D\subseteq C\\D\text{ a fine left cell}}}[(M_D^Y)_K]
 \qquad\text{in }K_0(H_K\text{-mod}).
\end{equation}
Then all conclusions of Theorem~\ref{thm:ranktransfer} hold. If $(M_C^X)_K$ is multiplicity-free, each nonzero left-cell layer is a single fine cell module, and the analogous assertion holds for right cells.
\end{theorem}
\begin{proof}
In the fine filtration of the regular module, \eqref{eq:layer} has generic left constituents all of label $E_j$. The distinct labels and split semisimplicity identify the two-sided ideals as
\begin{equation}\label{eq:blocks}
 (J_j)_K=\bigoplus_{k\le j}\operatorname{End}_K(E_k)
\end{equation}
inside the Wedderburn decomposition. Indeed, every nonzero two-sided ideal quotient is the sum of entire matrix blocks with precisely its simple left constituent labels. For any coarse left lower set $A$, take a linear extension of its coarse left-cell order; its coordinate filtration has sections the corresponding $M_C^X$. By \eqref{eq:kzerotransfer} the multiplicity of $E_k$ in $(I_A)_K$ is the number $m_k(A)$ of fine left cells in $A\cap\mathfrak d_k$. The intersection with $(J_j)_K$ selects exactly the constituents with $k\le j$, giving
\[
 \dim_K((I_A)_K\cap(J_j)_K)
 =\sum_{k\le j}m_k(A)\dim_K E_k=|A\cap S_j|.
\]
This verifies \eqref{eq:rankequality}, and Theorem~\ref{thm:ranktransfer} applies. In the multiplicity-free case $C$ contains at most one fine left cell from each $\mathfrak d_j$. The right assertion follows using $*$.
\end{proof}

\begin{remark}
Under the split semisimplicity hypothesis of Theorem~\ref{thm:transfer}, if $K$ has characteristic zero, \eqref{eq:kzerotransfer} is equivalent to equality of trace characters. Over a field of positive characteristic it is necessary to use the integral multiplicities, rather than trace equality alone: for example, two copies of any module have identically zero trace character in characteristic two. The rank criterion itself makes no semisimplicity or characteristic assumption.
\end{remark}

\subsection{Simultaneous lower-set filtrations}

\begin{corollary}[An adapted basis for all lower sets]\label{cor:simultaneous}
Under the hypotheses of Theorem~\ref{thm:transfer}, let $C$ be a coarse cell of any of the three types and let $I^\pm$ be its defining coordinate ideals. For each lower set $S$ of the fine two-sided-cell poset, identify $S$ with the union of its cells and set
\[
 J_S=\sum_{w\in S} Rb_w,\qquad
 F_S=((I^+\cap J_S)+I^-)/I^-\subseteq M_C^X .
\]
There is a single basis $(f_w)_{w\in C}$ of $M_C^X$ unitriangular with respect to its coarse cell basis such that
\begin{equation}\label{eq:alllower}
 F_S=\bigoplus_{w\in C\cap S}Rf_w
 \qquad\text{for every such }S .
\end{equation}
Consequently the submodules $F_S$ satisfy
\[
 F_S+F_T=F_{S\cup T},\qquad
 F_S\cap F_T=F_{S\cap T},
\]
also after arbitrary scalar extension. Every linear extension of the fine two-sided order gives a filtration with the sections described in Theorem~\ref{thm:ranktransfer}, using this same adapted basis.
\end{corollary}
\begin{proof}
The rank computation in the proof of Theorem~\ref{thm:transfer} holds for every fine two-sided lower set $S$: such a set is the initial union of some linear extension. The same rank identity for coarse right lower sets follows by applying $*$. For coarse two-sided lower sets it is already a left lower-set identity. Thus in each case Lemma~\ref{lem:triangular} gives unitriangular bases of $I^\pm\cap J_S$ with leading indices $A^\pm\cap S$, where $A^\pm$ are the coarse lower sets defining $I^\pm$. It follows that
\[
 \dim_K (F_S)_K=|A^+\cap S|-|A^-\cap S|=|C\cap S|.
\]
For $w\in C$, let $S(w)$ be the principal lower set of its fine two-sided cell. Choose a vector of the unitriangular intersection basis of $I^+\cap J_{S(w)}$ with leading index $w$. Its image $f_w$ in $M_C^X$ is still unitriangular with leading index $w$: passage from the standard basis to the coarse basis is unitriangular and quotienting by $I^-$ merely deletes the coordinates in $A^-$. The $f_w$ form a basis of the whole coarse quotient. If $w\in C\cap S$, then $S(w)\subseteq S$, and hence $f_w\in F_S$. The span of these selected vectors is a coordinate direct summand of this basis, has rank $|C\cap S|$, and lies in $F_S$. Since a coordinate direct summand is equal to its fraction-field span intersected with the ambient free module, the two submodules are equal. This proves \eqref{eq:alllower}. The sum and intersection statements now follow in one common basis, before and after scalar extension; the intersection formulas themselves commute with scalar extension by the last paragraph of the proof of Theorem~\ref{thm:ranktransfer}. The sections along every linear extension are those of that theorem. The family of submodules $F_S$ is defined intrinsically from the two specified coordinate bases; the adapted basis constructed here need not be unique, and the coordinate direct sums in \eqref{eq:alllower} are statements about $R$-modules, not assertions of splitting as algebra modules.
\end{proof}

\begin{example}[Incomparable fine labels]
Let $H=R^3$ with coordinatewise multiplication, and let $e_1,e_2,e_3$ be the coordinate idempotents, ordered by their subscripts. Use $b_i=e_i$ and
\[
 a_1=e_1,\qquad a_2=e_2+e_1,\qquad a_3=e_3+e_2.
\]
Take a single coarse cell and three mutually incomparable fine singleton cells in each of the three preorders. Their lower spans are ideals, and the identity is an involution. The coarse quotient is the regular module, with the three simple coordinate characters over the fraction field. For every subset $S$ of the fine labels, $F_S=\bigoplus_{i\in S}Re_i$. The single adapted basis expressed in coarse coordinates is
\[
 f_1=a_1,\qquad f_2=a_2-a_1,\qquad f_3=a_3-a_2+a_1.
\]
For example, $F_{\{1,3\}}\cap F_{\{2,3\}}=Rf_3$ and their sum is $H$. This illustrates why the simultaneous lower-set assertion is stronger than the assertion for any one linear extension.
\end{example}

\begin{corollary}\label{cor:grouptransfer}
For augmented Kazhdan--Lusztig bases in $\ZZ W$, it suffices to verify refinement of the three cell partitions, the bijective labeling and irreducibility of fine left cells over $\CC$, incomparability of fine left cells in a fine two-sided cell, inversion stability of the fine two-sided cells, and the coarse character identity. No isomorphism hypothesis on the integral fine left-cell lattices is needed.
\end{corollary}
\begin{proof}
Take $R=\ZZ$, $K=\CC$, and the group-element basis ordered by any linear extension of Bruhat order. The augmented bases are unitriangular, and Maschke's theorem \cite{Serre} gives split semisimplicity. Coordinate lower ideals and their quotients are obtained from the Hecke-algebra ones by specialization. Apply Theorem~\ref{thm:transfer}.
\end{proof}

\section{Semicontinuity across positive and zero parameter walls}\label{sec:semi}

We apply Theorem~\ref{thm:transfer} to the type $B$ chamber decomposition, first at the positive walls and then at the two coordinate axes. We then show that every hyperplane of the arrangement is essential.

\subsection{A rank-change identity on two-quotients}

\begin{lemma}[Moving through the full open boundary]\label{lem:rankchange}
Let $T$ be a rank-$q$ standard domino tableau of shape $\lambda$. Move through all its noncore open cycles, then elevate the rank by moving through the core cycles. The resulting rank-$(q+1)$ shape $\lambda^\uparrow$ is characterized by
\begin{equation}\label{eq:rankquot}
 q_{q+1}(\lambda^\uparrow)=q_q(\lambda).
\end{equation}
In particular it depends only on $\lambda$, not on its filling.
\end{lemma}
\begin{proof}
By the description of $HC(p)$ in
\cite[p.~417, between Definitions~2.10 and 2.11]{PietrahoConstruct},
the removable variable squares outside the enlarged core are the
initial squares of the noncore open cycles. The addable ones
outside that core are the final squares of both noncore and core
open cycles. Thus moving through all open cycles vacates the former
and fills the latter. The new core includes the whole diagonal
$i+j=q+2$. For the core step on the diagonal pair, see
\cite[Corollary~3.11]{PietrahoRelation}.
For the diagonal pair, performing the noncore moves first has the same shape effect as performing all open moves together with the old grid, followed by core enlargement. Indeed the diagonal squares used in the alternative-domino comparisons are fixed squares in that old grid, so their labels (including the zero and infinity conventions at the boundary) are unchanged by noncore moves. In the defining overlap graph the components are the cycles. Moving a cycle interchanges its original and alternative positions and leaves every other cycle unchanged, by the moving-through rule of \cite[Section~2.2]{PietrahoRelation}. In particular the core-adjacent cycles are the same after the noncore moves. Pietraho's rank-change formula \cite[Corollary~3.11]{PietrahoRelation} then performs exactly these remaining cycles in the diagonal pair, with all newly core squares filled by zero. This is also the disjoint-cycle case of the rank-change rule recalled in Section~\ref{subsec:semiprelim}.

Use the beta numbers at length $k\equiv q+1\pmod2$, chosen sufficiently large. Let $B$ be their set and $e,o$ the numbers of even and odd entries. The core condition gives $e-o=q+1$. Keeping both quotient partitions while increasing the core rank by one increases the number of even-runner beads by one and keeps the odd-runner count unchanged (use length $k+1$ for the new partition). Adding a zero part at the bottom of the even runner and shifting its previous bead numbers by two thus gives the set
\begin{equation}\label{eq:betaraise}
 B^\uparrow=\{p+2:p\in B,\ p\text{ even}\}\cup\{p:p\in B,\ p\text{ odd}\}\cup\{0\}.
\end{equation}
To interpret \eqref{eq:betaraise}, sort the old beta numbers in decreasing order. An even bead can cross only an immediately preceding odd bead greater by one. Such a crossing corresponds to two consecutive equal row lengths, and both row lengths are unchanged by the pair of shifted beads after passing to length $k+1$. For an uncrossed even bead the row length increases by one, and for an uncrossed odd bead it decreases by one. In these cases the added or removed square has sum of indices congruent to $q$ modulo two: this follows from $p_i=\lambda_i+k-i$ and the parity of $k$. Crossings are exactly the obstructions to adding or removing those individual boundary squares in a partition diagram. The appended zero provides the new padding row. The abacus diagram has core $\delta_{q+1}$ by construction, so no uncrossed removal can delete a square of that core. The resulting diagram is precisely the variable boundary switch, including its core enlargement. This proves \eqref{eq:betaraise} for the rank-elevated tableau shape, and the two-runner construction proves \eqref{eq:rankquot}.
\end{proof}

\begin{example}\label{ex:rankchange}
Take $q=0$, $\lambda=(4,2)$, $k=5$. The beta set and its image under \eqref{eq:betaraise} are
\[
 \{8,5,2,1,0\}\longmapsto\{10,5,4,2,1,0\}.
\]
The image corresponds to $(5,1,1)$ with core $(1)$. Subtracting the runner staircases before and after the transformation gives the same ordered quotient $((2),(1))$. Thus the two shapes, although different partitions, label the same ordinary type $B_3$ irreducible in their respective chambers.
\end{example}

\subsection{Positive walls}

\begin{theorem}\label{thm:positivewall}
Bonnaf\'e's semicontinuity Conjecture B holds at every positive wall $b=ra$, $1\leq r<n$, for both adjacent chambers and for all three cell types. In the left and right cases one can take a single fine cell module in each nonzero layer.
\end{theorem}
\begin{proof}
For the moment take integral positive weights. The chamber and wall classification is given by (H1)--(H2) of Section~\ref{subsec:inputs}. A fine two-sided cell is a shape, its left modules afford the corresponding generic simple, and distinct shapes have distinct labels. Distinct left cells in the same shape are incomparable by P4 and P9. By Corollary~\ref{cor:grouptransfer}, only the coarse-cell character identity for the two chambers remains to be verified.

Set $q=r-1$ and use the $C^-$ convention for labels. For a wall left cell $C$ let $\mathcal S_q(C)$ be the set of shapes of its rank-$q$ recording tableaux. The labelled wall formula (H2), \cite[Proposition~3.1 and (3.15)]{TangDomino}, states that the corresponding lower-rank fine left cells have distinct labels and
\begin{equation}\label{eq:lowerchar}
 \chi_C=\sum_{\lambda\in\mathcal S_q(C)}E^{q_q(\lambda)}.
\end{equation}
Thus the required character formula holds on the lower side. For each such shape take its recording tableau $T$ in $C$. Move through all noncore open cycles to obtain $\widetilde T$; this tableau is in the same wall class. By inverse domino insertion there is an involution $d$ with $G_q(d)=(\widetilde T,\widetilde T)$, and $d\in C$. For this diagonal pair the rank-change theorem gives $G_{q+1}(d)=(T',T')$ by moving through the core cycles of $\widetilde T$. Lemma~\ref{lem:rankchange} identifies its shape as $\lambda^\uparrow$ with label $q_q(\lambda)$. The higher-rank left cell $D_\lambda$ containing $d$ is entirely contained in $C$ by refinement. Distinct $\lambda$ give distinct labels and thus distinct higher-rank cells. Finally,
\[
 \sum_{\lambda\in\mathcal S_q(C)}|D_\lambda|=
 \sum_{\lambda\in\mathcal S_q(C)}\dim E^{q_q(\lambda)}=\chi_C(1)=|C|.
\]
Therefore these are all the higher-rank cells in $C$, and their character sum is also \eqref{eq:lowerchar}. Apply Theorem~\ref{thm:transfer} separately on the two sides. The multiplicity-free property is part of \eqref{eq:lowerchar}; inversion gives the right-hand assertion as well. Apply the finite-support specialization of Lemma~\ref{lem:specialize} to the two weights (separately if their ordered groups differ). It preserves the augmented bases and preorders and their respective facet signs, so the conclusion holds over arbitrary ordered parameter groups. In particular the argument applies to every weight in either incident chamber, not just a chosen infinitesimal lift of the wall.
\end{proof}

\subsection{The asymptotic axis \texorpdfstring{$a=0$}{a=0}}

Let $N=(C_2)^n$ be the subgroup of coordinate sign changes and $K=\mathfrak S_n$. For $w\in W_n$, let $J(w)=\{i:w_i<0\}$ be its negative positions. At $a=0$, $b>0$, the $N$-cells are singletons (its Coxeter generators commute). By \eqref{eq:indzero}, the wall left cells are
\[
 C_J=\{w:J(w)=J\},\qquad J\subseteq\{1,\ldots,n\}.
\]
The right cells are their inverse images under inversion, and the two-sided cells are indexed by $|J|$. In the incident asymptotic chamber the recording bitableau determines $J(w)$, so its cells refine these axis cells. The subgroup $K$ is transitive by left multiplication on $C_J$, which proves the left-cell join formula of Conjecture A. The right and two-sided formulas follow by inversion and by allowing left and right multiplication.

For the integral assertion work in the $C^-$ convention and let $\theta_J$ be the linear sign character of $N$ with value $-1$ on the sign-change generators indexed by $J$ and $+1$ on the others. Formula \eqref{eq:indzero} identifies the wall left cell module with $\operatorname{Ind}_N^{W_n}\ZZ_{\theta_J}$. Put $m=|J|$. By the restriction rule in Section~\ref{sec:prelim}, the wreath-product irreducible $E^{\alpha,\beta}$ restricts to $N$ with each sign character of weight $|\beta|$ occurring with multiplicity $f^\alpha f^\beta$, where $f^\nu$ counts ordinary standard tableaux of shape $\nu$. Consequently
\begin{equation}\label{eq:asympchar}
 \chi_{C_J}=\sum_{\substack{|\alpha|=n-m\\|\beta|=m}}f^\alpha f^\beta E^{\alpha,\beta}.
\end{equation}
The number of recording bitableaux of shape $(\alpha,\beta)$ with negative positions exactly $J$ is $f^\alpha f^\beta$: fill the two components with their fixed subsets of labels in increasing order relative to ordinary standard tableaux. Thus \eqref{eq:asympchar} is the character sum of all fine left cells in $C_J$. The asymptotic cell classification and cellularity theorem verify the other assumptions of Theorem~\ref{thm:transfer}. It supplies the integral filtrations on this axis, even though \eqref{eq:asympchar} is usually not multiplicity-free.

\begin{example}
At $n=4$ take $J=\{1\}$. The fine shapes in $C_J$ have second component $(1)$ and first component $(3),(2,1),(1,1,1)$. Their multiplicities in \eqref{eq:asympchar} are $1,2,1$, and the respective dimensions are $4,8,4$. Their contributions have total dimension $4+16+4=24=|C_J|$. The integral filtration groups the two copies of the middle cell lattice in its single homogeneous layer; no claim of an integral direct sum across distinct layers is needed.
\end{example}

\subsection{The axis \texorpdfstring{$b=0$}{b=0}: the local join relation}

Put $D=W(D_n)$, so $W_n=\langle t\rangle\ltimes D$. Each axis left cell is $C=\Gamma\sqcup t\Gamma$ for a $D$-left cell $\Gamma$. For $n\geq4$, Lemma~\ref{lem:Ddictionary} identifies this union as a full special-recording-tableau fibre, hence a union of complete $Q^0$-fibres. Define $\mathcal R_n$ to be the equivalence relation generated by the small-positive-chamber left cells ($0<b<a$) and by $w\leftrightarrow tw$. For $n\geq4$ the preceding description gives $\mathcal R_n\subseteq\sim_L^{b=0}$; for $n=2,3$ we establish equality in the next lemma. We then use local generation in larger ranks.

\begin{lemma}[The local zero-wall identity]\label{lem:B4}
For $n=2,3,4$, with weights written $(a,b)$,
\begin{equation}\label{eq:B4}
 \sim_L^{(1,0)}=\big\langle\sim_L^{(2,1)},\ (w,tw):w\in W_n\big\rangle.
\end{equation}
\end{lemma}
\begin{proof}
For $n=2$ use \cite[Proposition~5.1]{BonnafeSemi}. For
$n=3,4$ put $T=Q^0(w)$ and write $G_0(w^{-1})=(T,U)$.
By (H1) and the bijection \eqref{eq:RS}, we are free within a
fine left cell to replace $U$ by any tableau of the same shape.
After contracting each such cell to its recording tableau $T$,
every $t$-step reverses a set of arcs of $M_T$, as described in
Section~\ref{subsec:rankzeropaths}. We show that these steps
generate every choice of arc reversals.

First, an outer arc can be reversed on its own. Start with $U=T$
and choose a new $U$ with the same shape and matching whose first
edge lies on the specified arc. The alternating circuit is just
that doubled arc. Since $h^2\le n\le4$, this deals with all cases
except two nested arcs. In this last case $n=4$ and the four
single blocks are $-2,-1,0,1$. Their colors have the form
$(e,f,1-f,1-e)$. If $e=f$, reverse the outer arc first. The
resulting list in either case has the form $(i,1-i,i,1-i)$.

Choose for $U$ the tableau with word of greater contents
\[
             (1-i,\,-1-i,\,i,\,3-i).
\]
The first three moves form the path joining the first two blocks,
and the last joins the other two, with precisely the required
colors \cite[Example~7.4]{ZhangMolecules}. Thus $U$ has the
required shape. The two matchings, shown above and below the
blocks, form a single alternating circuit.
\begin{center}
\begin{tikzpicture}[x=1.65cm,y=1cm,thick]
\foreach \x/\j in {0/-2,1/-1,2/0,3/1}{
  \fill (\x,0) circle (1.7pt);
  \node[fill=white,inner sep=1.2pt] at (\x,-1.02) {$\j$};
}
\draw (0,0) .. controls (0,1.35) and (3,1.35) .. (3,0);
\draw (1,0) .. controls (1,.65) and (2,.65) .. (2,0);
\draw[densely dashed] (0,0) .. controls (0,-.75) and (1,-.75) .. (1,0);
\draw[densely dashed] (2,0) .. controls (2,-.75) and (3,-.75) .. (3,0);
\node[left] at (-.25,.61) {$M_T$};
\node[left] at (-.25,-.42) {$M_U$};
\node[left] at (-.25,-1.02) {\small block};
\end{tikzpicture}
\end{center}
The $t$-step reverses both arcs of $T$. Composing with one outer
reversal, before or after this step as required by the initial
colors, gives the inner reversal alone. This proves the assertion
for nested arcs. For $n=4$ the resulting open-cycle classes give
exactly the axis cells by Lemma~\ref{lem:Ddictionary}(1)--(2).

For $n=3$ there is exactly one arc. Indeed, the absence of single
blocks would give equal quotient components, impossible for odd
$n$. Each class of $\mathcal R_3$ therefore consists of two fine
fibres with opposite ordered labels. There are
$4+6+6+4=20$ fine fibres, by counting standard bitableaux according
to the size $0,1,2,3$ of the first component. Thus
$\mathcal R_3$ has ten classes. The group $W(D_3)\simeq\mathfrak S_4$
has $1+3+2+3+1=10$ left cells, giving ten axis cells by
\eqref{eq:indzero} and its cell description.

Every $D_3$ left cell is generated by left $A_2$ stars.
For $s_1,s_2$ the descent tests agree with those in type $B_3$,
since the positive $D_3$ roots are the long positive $B_3$ roots.
The stars therefore preserve the fine relation. Left translation
by $t$ carries the tests and products for $ts_1t,s_2$ to those
for $s_1,s_2$, as $t$ permutes the two end roots of $D_3$.
These edges also lie in $\mathcal R_3$. Each axis cell
$\Gamma\sqcup t\Gamma$ is consequently contained in a class of
$\mathcal R_3$. Equality follows from the count.
\end{proof}

\begin{lemma}[Locality of the four fork operators]\label{lem:forklocal}
Let $w=xz$ with $x\in W_4$ and $z$ minimal in the right coset $W_4z$. Every one of these multivalued operations $T$ satisfies $T(xz)=T(x)z$ (including equality of domains). This assertion applies to both parity cosets of the signed permutation group $W_4$.
\end{lemma}
\begin{proof}
If $g\in W_4$ and $p$ is one of the four fork reflections, the sign of $(gxz)^{-1}(\alpha_p)$ equals the sign of $(gx)^{-1}(\alpha_p)$, since $z^{-1}$ sends the positive roots of the standard $B_4$ subsystem to positive roots. This proves the descent-test assertion simultaneously on all possible left multiples, not only on $x$ itself. The unique star choice for each adjacent pair therefore commutes with the coset embedding. Equalities and inequalities of their outputs are preserved because multiplication by $z$ is injective. The table gives identical source and target tests and the four candidate left multipliers are identical; hence the assertion for every multivalued map. No parity assumption on the local factor $x$ occurs in the argument.
\end{proof}

\begin{proposition}\label{prop:zerojoin}
For every $n\geq2$, $\sim_L^{b=0}=\mathcal R_n$; the corresponding right and two-sided join formulas hold.
\end{proposition}
\begin{proof}
For $n\leq4$ use Lemma~\ref{lem:B4}, together with the parameter independence on the open small-positive chamber. For $n>4$ use the local generation of Lemma~\ref{lem:Ddictionary}(3). The ordinary $A_2$ operations away from the fork are ordinary left stars in type $B$ as well. They preserve the small-positive left cells: the length-one KL coefficient and the two distinct left descent sets give the two opposing left preorder steps. If the star involves $t s_1t,s_2$, conjugating the operation by left multiplication by $t$ replaces this pair by $s_1,s_2$. Its edges are consequently also in $\mathcal R_n$.

For the multivalued operators take $W_4=\langle t,s_1,s_2,s_3\rangle$ and write $w=xz$ with $z$ minimal in $W_4z$. Lemma~\ref{lem:forklocal} identifies domains and outputs, so each output is $x'z$ with $x'\in T(x)$. If $x$ is even, the equivariance and the converse of the type $D$ operator theorem imply that $x,x'$ belong to the same equal-parameter $D_4$ left cell. If $x$ is odd, right multiplication by $t$ makes $xt$ even and preserves the positive roots of $D_4$: it exchanges the two fork roots and fixes the other simple roots. Thus the left descent and star tests are unchanged, and $x't\in T(xt)$. The even case gives equality of the zero-wall left cells of $xt,x't$. At zero weight on $t$ one has $C_{ut}=C_uT_t$ by the zero-weight semidirect-product description. Right multiplication by $t$ therefore transports left preorders, giving the same zero-wall left cell for $x,x'$.

Lemma~\ref{lem:B4} joins $x$ to $x'$ by local small-positive left-cell relations and left multiplication by $t$. The parabolic right-coset transport of Section~\ref{subsec:voganprelim} \cite[Lemma~4.3, arXiv v2]{GeckRelative} transports each of these edges to $W_4z$: it preserves the local left-cell steps, and
$t(xz)=(tx)z$ gives the assertion for $t$-steps. Thus $xz\,\mathcal R_n\,x'z$. All the $D_n$ generating edges are now in $\mathcal R_n$. Each $D_n$ left cell, and then its union with its $t$-translate, lies in a single $\mathcal R_n$-class. This gives the reverse inclusion and proves the left assertion. Inversion gives the right assertion; the two-sided assertion follows by joining the left and right ones, using the type $D$ equality of the two-sided equivalence and the join of the left and right equivalences and the semidirect product description.
\end{proof}

\subsection{The axis \texorpdfstring{$b=0$}{b=0}: character and integral identities}

For $n=2$ the character identity follows from
\cite[Proposition~5.1]{BonnafeSemi}. For $n=3$ use $C^-$ and let
$C=\Gamma\sqcup t\Gamma$ be an axis cell. By the proof of
Lemma~\ref{lem:B4} its two fine cells have labels
$(\alpha,\beta)$ and $(\beta,\alpha)$ with $\alpha\ne\beta$.
They restrict to the same irreducible
$F=F^{\{\alpha,\beta\}}$ of $D=W(D_3)$. We compare
\[
 \chi_C=\operatorname{Ind}_D^{W_3}\chi_\Gamma,\qquad
 E^{\alpha,\beta}+E^{\beta,\alpha}=\operatorname{Ind}_D^{W_3} F
\]
as characters, using \eqref{eq:indzero} and the index-two rule.
Both have degree $|C|$. For $s=s_1$ the diagonal entry at $w$
of the augmented generator depends only on whether
$s\in\mathcal L(w)$, with the same convention on the axis and
in the chamber. Summing those entries over the disjoint union of
the two fine cells gives equality of the two characters at $s$.

For a character $\psi$ of $D$, the induced value at $s$ is
$\psi(s)+\psi(tst)=2\psi(s)$, since the two end reflections
correspond to transpositions in $\mathfrak S_4$. At the identity
the degree also doubles. Thus $\chi_\Gamma$ and $F$ have the same
degree and transposition trace. Both are irreducible, so the
type $A_3$ character values in Section~\ref{sec:prelim} give
$\chi_\Gamma=F$. This proves the required character identity.
Corollary~\ref{cor:grouptransfer} gives the integral filtrations in
these two ranks.

For $n\geq4$, keep the $C^-$ convention. Let $C=\Gamma\sqcup t\Gamma$ and let $T_1,\ldots,T_k$ be the corresponding $D$ open-cycle class of rank-zero recording tableaux. Put $(\alpha_i,\beta_i)=q_0(\sh T_i)$. Its shapes are distinct, and $C$ is the disjoint union of the fine $Q^0$-fibres of these tableaux. By the open-chamber input their labels are $E^{\alpha_i,\beta_i}$.

By Lemma~\ref{lem:Ddictionary}(2), in a nonsingleton class the nonsplit constituents of $\Gamma$ are indexed by the unordered pairs obtained from the shape list, each appearing twice in the list of ordered labels. Since the ordered labels are distinct, these appearances are precisely the two orientations $(\alpha,\beta),(\beta,\alpha)$. In the degenerate singleton case the shape is interpreted by the corresponding split constituent. Equivalently, the necessity of a split label in that case follows from $|C|=2|\Gamma|$: a unique fine cell has size $\dim E^{\alpha,\beta}$, whereas induction of an ordinary nonsplit constituent would already have twice that dimension. The same dimension identity excludes additional multiplicities once the stated constituents have been accounted for. Now \eqref{eq:indzero} and the Clifford rules give
\begin{equation}\label{eq:smallchar}
 \chi_C=\operatorname{Ind}_D^{W_n}\chi_\Gamma
       =\sum_{i=1}^k E^{\alpha_i,\beta_i}.
\end{equation}
This is the required character identity at $b=0$. Apply Theorem~\ref{thm:transfer} with the small-positive chamber as $Y$: its hypotheses follow from the same open-chamber cell theorem and P4 and P9 used at the positive walls. The left, right, and two-sided integral filtrations follow.

\begin{example}
For $B_2$ at $b=0$, write $t,s$ for the generators and $w_0=tsts$. The axis left cells are
\[
 \{1,t\},\quad \{s,ts\},\quad \{st,tst\},\quad \{sts,w_0\}.
\]
In the small-positive chamber each outer pair splits into singleton left cells, while the two middle pairs are left cells already. Adding the $t$-translation recovers the four axis classes. In particular the first axis module has a filtration by the two one-dimensional chamber modules, as the general transfer theorem predicts. This is also the rank-two instance of \eqref{eq:B4}.
\end{example}

\subsection{Completion of the essential arrangement}

In finite type the existence of an arrangement giving constancy
on facets is due to Geck, as recorded in
\cite[Proposition~5.7]{BonnafeSemi}. We determine the essential
lines, the boundary equivalences and the integral filtrations
simultaneously in type $B$.
\begin{theorem}[Semicontinuity in type $B$]\label{thm:semi}
Conjectures A and B of \cite{BonnafeSemi} hold for $W_n$, $n\geq2$. The essential arrangement is
\begin{equation}\label{eq:arrangement}
 \mathcal A_n=\{a=0,b=0\}\cup\{b=ia,\ b=-ia:1\leq i<n\}.
\end{equation}
In particular this gives Conjecture C of \cite[\S5.D]{BonnafeSemi}.
\end{theorem}
\begin{proof}
The strict positive chambers and their internal walls are described by the domino classification and wall join theorem. Theorem~\ref{thm:positivewall} gives the integral filtration for both incident chambers. Conjecture B also allows the coarse parameter to lie in the chamber itself. If $X,Y$ belong to the same open chamber, the cell partitions agree, and the irreducible labels of all their left cells agree by the labelled noncritical theorem (by the signed Robinson--Schensted description in the asymptotic chamber). The refinement and character hypotheses of Corollary~\ref{cor:grouptransfer} therefore hold with identical partitions, giving an isomorphism of the corresponding augmented integral cell modules in all three cell types. This argument does not require equality of their preorders or of their augmented bases. The preceding two axis arguments give the required joins with the zero-weight translations and the integral filtration on the remaining positive-quadrant boundary. At the origin the entire group is one cell of each kind, since the KL basis is the group-element basis and multiplication by the generators connects the regular module. The ordinary coordinate ideal filtration for any incident chamber then gives the required filtration of the regular left, right, or two-sided module. Sign reversal of weight conjugacy classes, with the simultaneous character twist of Section~\ref{subsec:semiprelim}, gives all negative chambers and walls. Thus \eqref{eq:arrangement} satisfies the chamber and boundary requirements in the two-parameter formulation of Conjecture A and also satisfies Conjecture B.

It remains to show minimality in the sense of \cite[Proposition~3.11 and Remark~3.13]{BonnafeSemi}. It suffices to show that removing any listed hyperplane violates constancy of the left-cell partition on facets: Conjecture A is required for all three cell types. At $b=0$ the elements $1,t$ are left equivalent, whereas in any strictly positive chamber they have distinct right descent sets. The same argument for $1,s_1$ applies at $a=0$. Thus both axes are essential.

Fix $1\leq i<n$ and set $q=i-1$. Work first in the standard parabolic $B_{q+2}$. The partition
\[
 \lambda=(q+2,q+2,q,q-1,\ldots,1)
\]
has core $\delta_q$ and $2(q+2)$ noncore squares. Indeed, starting with $\delta_q$ add, in order, $q$ vertical dominoes with squares $(q+2-j,j),(q+3-j,j)$ for $1\leq j\leq q$. The remaining four squares constitute the upper right $2\times2$ square block. Fill it with two horizontal dominoes in increasing row order to get $P_H$, or with two vertical ones in increasing column order to get $P_V$. These are standard tableaux of the same shape, and $\operatorname{spin}(P_V)=\operatorname{spin}(P_H)+1$. For instance when $q=2$ the tableaux are
\[
 P_H=\begin{array}{|c|c|c|c|}\hline0&0&3&3\\\hline0&2&4&4\\\cline{1-2}1&2&\multicolumn{2}{c}{}\\\cline{1-2}1&\multicolumn{3}{c}{}\\\cline{1-1}\end{array},\qquad
 P_V=\begin{array}{|c|c|c|c|}\hline0&0&3&4\\\hline0&2&3&4\\\cline{1-2}1&2&\multicolumn{2}{c}{}\\\cline{1-2}1&\multicolumn{3}{c}{}\\\cline{1-1}\end{array}.
\]
Take $x,y$ with $G_q(x)=(P_H,P_H)$ and $G_q(y)=(P_V,P_H)$. They are left equivalent in $qa<b<(q+1)a$ but have negative-letter counts differing by one, by the spin identity \cite[Lemma~8]{Lam}. For $b>(q+1)a$ in this parabolic the parameter is asymptotic; its recording bitableau determines the negative-letter count, so they are not left equivalent there. Parabolic restriction and transport imply that this difference remains a difference of ambient left equivalences in $B_n$. Hence the positive line $b=(q+1)a$ is essential, and sign reversal proves that its negative is essential. These are all the lines of \eqref{eq:arrangement}.

Finally apply the argument of \cite[Lemma~4.2]{TangDomino} with Lemma~\ref{lem:specialize} on the subgroup generated by the finitely many weight values. Include in its positive test set the positive exponents (or negatives of negative exponents) appearing in all nonleading KL expansions, and the positive differences of distinct exponents in each nonzero coefficient of each simple-generator KL product. Also include the nonzero defining forms $a,b,b\pm ia$, changing their signs when needed. This preserves strict triangularity and bar invariance, hence the specialized basis is the KL basis by uniqueness. No nonzero generator coefficient becomes zero, since its distinct monomials stay distinct. Zero defining forms stay zero under a homomorphism. Thus all cell preorders and facet signs are preserved. For each fixed weight in an arbitrary ordered group, this reduces its augmented lattice, its cell partition and its preorders to integral weights with the same facet signs. For incidence and comparison of chamber and boundary lattices apply this to both weights. The augmented bases agree with the original augmented ones because augmentation commutes with specialization. Thus the integral proof applies to the full positive-subset formulation of \cite{BonnafeSemi}, not only to the real plane. This completes the proof.
\end{proof}

\begin{example}
For $n=3$ the arrangement consists of the six lines $a=0$, $b=0$, $b=\pm a$, and $b=\pm2a$. In the first quadrant, starting at $b=0$, its successive open chambers have ranks $0,1,2$ (rank $2$ already gives the asymptotic theory). At each interior boundary there is a single-cell-layer filtration from each of the two adjacent chambers by Theorem~\ref{thm:positivewall}; the horizontal and vertical boundary filtrations use \eqref{eq:smallchar} and \eqref{eq:asympchar}, respectively. The negative quadrants are obtained by reflection and the associated sign twists.

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(180,153)(-90,-76)
\put(-68,0){\vector(1,0){140}}
\put(0,-62){\vector(0,1){129}}
\put(-56,-56){\line(1,1){112}}
\put(-56,56){\line(1,-1){112}}
\put(-29,-58){\line(1,2){58}}
\put(-29,58){\line(1,-2){58}}
\put(74,-3){$a$}
\put(4,69){$b$}
\put(48,10){$r=0$}
\put(26,46){\scriptsize $r=1$}
\put(3,52){\scriptsize $r=2$}
\end{picture}

{\small The parameter arrangement for $B_3$. The ranks in the positive quadrant are indicated.}
\end{center}
\end{example}

\section{Hecke-algebra semicontinuity and cellular layers}\label{sec:hecketransfer}

The filtration theorem admits a stronger application at the Hecke-algebra level. One must first specify a common algebra: cell modules for genuinely different Hecke parameters are not modules over the same algebra. The comparison below is made using an infinitesimal approach to a boundary, and then specializing the infinitesimal parameter to one.

\subsection{A common wall algebra}

Let $X:S\to\Gamma$ be a boundary weight and let $\mathcal U$ be an incident open chamber of the arrangement \eqref{eq:arrangement}. Choose an integral direction $d:S\to\ZZ$ (constant on the conjugacy classes of simple reflections) pointing into $\mathcal U$: every defining form vanishing at $X$ has the prescribed strict sign on $d$. Such a direction exists since the arrangement is rational. On the lexicographically ordered group $\Gamma\times\ZZ$ set
\[
 Y(s)=(X(s),d(s)),\qquad
 \widetilde R=\ZZ[\Gamma][u,u^{-1}],\qquad R=\ZZ[\Gamma].
\]
The first coordinate is the dominant one. Thus the sign of every defining form at $Y$ is its sign at $X$ if nonzero there, and otherwise its sign at $d$. In particular $Y$ lies in $\mathcal U$. The specialization $u\mapsto1$ induces the $R$-algebra identification
\begin{equation}\label{eq:commonwall}
 R\otimes_{\widetilde R}\Hh_Y\simeq\Hh_X,\qquad 1\otimes T_w^Y\mapsto T_w^X.
\end{equation}
The algebra identification \eqref{eq:commonwall} itself holds for arbitrary finite Coxeter groups and any integer weight direction $d$, independently of the type $B$ arrangement. For example, at $b=ra>0$ one may keep the long-root weight $(a,0)$ and take the short-root weight $(ra,1)$ or $(ra,-1)$. At $a=0<b$ one takes $(0,1)$ and $(b,0)$, respectively. At the origin any integral direction in the required open chamber works.

Write $a_w=C_w^X$ and $b_w=1\otimes C_w^Y$ in \eqref{eq:commonwall}, using the same KL convention on both sides. The two bases of $\Hh_X$ are unitriangular relative to $T_w^X$. Although both are bar invariant, in general $b_w\ne a_w$: the strict negativity condition for the lexicographic order may become a weak negativity condition under $u\mapsto1$. We keep the original $Y$-preorders as the index preorders for the second basis, without recomputing them after specialization. The coordinate lower ideals specialize to coordinate lower ideals because they are direct summands with coordinate complements. All their cell quotients specialize as well. Put
\[
 V_C^X=I_C^+/I_C^- \quad\text{over }\Hh_X,\qquad
 \overline V_D^Y=R\otimes_{\widetilde R} V_D^Y.
\]
The analogous notation will be used for right modules and two-sided quotients.

\subsection{Constant transition matrices and the general Hecke transfer}

The comparison of the two bases is particularly simple. We use the argument for positive type $B$ walls in \cite[proof of Lemma~4.10]{TangP}; neither the type nor the rank of the parameter group enters the argument. In fact it works for any weakly order-preserving homomorphism $\psi:\widetilde\Gamma\to\Gamma$ of totally ordered abelian groups. For a weight $Y$ with values in $\widetilde\Gamma$, put $X=\psi\circ Y$ and use the coefficient map $\ZZ[\widetilde\Gamma]\to R=\ZZ[\Gamma]$ sending each monomial $v^g$ to $v^{\psi(g)}$. Write $\widetilde R=\ZZ[\widetilde\Gamma]$ in this general situation. Base change along the induced ring homomorphism identifies $R\otimes_{\widetilde R}\Hh_Y$ with $\Hh_X$, carrying the standard basis to the standard basis, just as in \eqref{eq:commonwall}. The projection $\Gamma\times\ZZ\to\Gamma$ is the lexicographic special case.

\begin{lemma}[Constant integral transition]\label{lem:constant}
Let $(W,S)$ be finite, let $Y$ be a weight with values in a totally ordered abelian group $\widetilde\Gamma$, and let $\psi:\widetilde\Gamma\to\Gamma$ be a weakly order-preserving group homomorphism. Put $X=\psi\circ Y$. After the corresponding parameter specialization, the change-of-basis matrix expressing $(1\otimes C_w^Y)$ in $(C_w^X)$ is unitriangular with entries in $\ZZ$.
\end{lemma}
\begin{proof}
Use the negative-exponent KL convention $C^+$. Every strictly negative exponent of $\widetilde\Gamma$ has nonpositive image under $\psi$. Hence both bases, when expressed in the standard basis, have unitriangular matrices over the subring $\ZZ[\Gamma_{\leq0}]$. The inverse of a unitriangular matrix over any ring has entries in that ring. Consequently the coefficients of $1\otimes C_w^Y$ in the $C^X$-basis belong to $\ZZ[\Gamma_{\leq0}]$. The specialization commutes with bar, and each basis consists of bar-invariant elements. Uniqueness of expansion makes every transition coefficient bar invariant. Its exponents therefore lie also in $\Gamma_{\geq0}$, so that it belongs to $\ZZ$. The same proof works with the reversed exponent convention, using $\ZZ[\Gamma_{\geq0}]$ in the first step. This argument includes zero and negative weights.
\end{proof}

\begin{theorem}[Hecke-algebra transfer for finite Coxeter groups]\label{thm:generalhecke}
Let $(W,S)$ be finite, and let $X=\psi\circ Y$ as in Lemma~\ref{lem:constant}. Suppose the $Y$-partitions refine the respective $X$-partitions, each fine two-sided cell is invariant under inversion, and distinct fine left cells in the same fine two-sided cell are incomparable in the original $Y$-preorder. Suppose moreover that after augmentation the fine two-sided cells are bijectively labelled by $\operatorname{Irr}_{\CC}(W)$, their left cell modules afford the indicated irreducibles, and for every coarse left cell $C$ the complex augmented character is the sum of the characters of its constituent fine left cells.

Then all the conclusions of the rank transfer theorem hold for the two bases $C^X$ and $1\otimes C^Y$ of $\Hh_X$ over $R=\ZZ[\Gamma]$, with the index preorders of $X$ and $Y$ before specialization. In particular, the sections of the wall cell filtrations are the direct sums of the specialized fine cell modules on the indicated index sets, with a single fine two-sided quotient per nonzero two-sided layer. Each multiplicity-free augmented one-sided character gives single-cell layers. All the filtrations, including the intersection construction and the algebra-with-involution identifications, commute with arbitrary further scalar extension. Moreover the single adapted basis of Corollary~\ref{cor:simultaneous} exists for the family of all fine two-sided lower sets over the common Hecke algebra.
\end{theorem}
\begin{proof}
After augmentation the two bases in Lemma~\ref{lem:constant} are the original augmented bases for $X$ and $Y$ in $\ZZ W$. The character hypotheses over $\CC$ imply \eqref{eq:kzerotransfer}; the calculation in the proof of Theorem~\ref{thm:transfer} gives \eqref{eq:rankequality} for the augmented coordinate spans, for every coarse lower set $A$ and every fine initial union $S_j$.

The integer transition matrix of Lemma~\ref{lem:constant} is unchanged by augmentation. In the $C^X$-coordinates, the columns for the two spans $I_A$ and $J_j$ therefore have precisely the same integer matrices before and after augmentation. The rank of their combined columns is the same over $\CC$ and over the fraction field of $R$: a matrix with integer entries has the same rank over any characteristic-zero field, as is seen from its nonzero minors. The group ring of the ordered abelian group $\Gamma$ is a domain of characteristic zero (the largest exponent of a product of two nonzero elements has nonzero coefficient). Since the individual spans have ranks $|A|$ and $|S_j|$, the equality of the sum ranks gives \eqref{eq:rankequality} over $R$. No semisimplicity of a specialized Hecke algebra is needed.

Both bases have their coordinate lower-set ideal properties, since those for $Y$ survive the specialization. Incomparability refers to the original fine preorders and is retained by keeping these preorders as the index orders, rather than recomputing them from specialized coefficients. The inversion anti-involution is shared by both bases; coarse two-sided cells are inversion-stable because they are unions of inversion-stable fine two-sided cells. Thus Theorem~\ref{thm:ranktransfer} applies over $R$. The rank calculation holds for every linear extension, and thus for all fine two-sided lower sets. The proof of Corollary~\ref{cor:simultaneous}, which only uses these rank identities, applies verbatim over $R$. The single-cell assertion follows from the labelled multiplicity-free augmented character identity. The scalar-extension statement includes augmentation, at which the resulting flag is exactly the flag defined using the two augmented bases and the same linear extension in \eqref{eq:transferflag}.
\end{proof}

\begin{example}[Specialization in type $A_1$]
Let $W=\{1,s\}$ with $s^2=1$, take $Y(s)=1$ and specialize $v$ to $1$, so that $X(s)=0$. The coarse KL basis is the group basis, and the specialized fine basis is $1,1+s$. The fine left cells are the two singletons, with $\{s\}$ the smaller one. The common wall algebra is $\ZZ W$, and the induced filtration of its unique coarse quotient is
\[
 0\subset \ZZ(1+s)\subset\ZZ W.
\]
The nonzero sections afford the trivial and sign representations, respectively. This sequence of $\ZZ W$-modules is not split: a lift of the sign generator has the form $1+m(1+s)$ and can be negated by $s$ only if $2m=-1$. The same filtration as an $R$-module is split for $R=\ZZ$, in accordance with the distinction in Corollary~\ref{cor:simultaneous}.
\end{example}

\begin{example}[A nonsplit filtration in the common wall algebra]\label{ex:B2filtration}
Consider $B_2=\langle s,t\mid s^2=t^2=(st)^4=1\rangle$ at equal positive wall weights $X(s)=X(t)=1$. Use the $C^+$ convention and the fine weight $Y(s)=(1,0)$, $Y(t)=(1,1)$, so $b>a$. Let $R=\ZZ[v,v^{-1}]$ and $k=v+v^{-1}$. Write $a_w=C_w^X$ and $b_w=C_w^Y|_{u=1}$. The rank-three words have the transition
\[
 b_{sts}=a_{sts}+a_s,\qquad b_{tst}=a_{tst}-a_t.
\]
All other basis elements agree. For example, before specialization the negative-exponent normalization gives $C^Y_{sts}=C^Y_sC^Y_tC^Y_s$ and $C^Y_{tst}=C^Y_tC^Y_sC^Y_t-(u+u^{-1})C^Y_t$; at the wall the corresponding corrections to the triple products are $-a_s$ and $-a_t$ respectively. These follow directly by the quadratic relations and bar-invariant triangularity.

The wall left cell $C=\{s,ts,sts\}$ has quotient basis $x=a_s,\ y=a_{ts},\ z=a_{sts}$ (images in the quotient). Modulo strictly lower left cells, the action is
\[
\begin{array}{c|ccc}
 &x&y&z\\\hline
 C_s^X &kx &x+z &kz\\
 C_t^X &y &ky &y
\end{array}
\]
by the same multiplication relations. The fine cells in $C$ are $\{ts,sts\}$ and $\{s\}$, in that order. The principal fine two-sided lower set containing $ts$ and $sts$ meets $C$ precisely in those two elements. Its intersection submodule contains the images $y$ and $x+z$ of $b_{ts}$ and $b_{sts}$, respectively. These span a coordinate direct summand of the adapted basis $x,y,x+z$ of rank two, which is the rank of the intersection submodule by the transfer theorem. Hence the intersection construction gives $F=Ry\oplus R(x+z)$. Its action on the displayed basis is
\[
 C_s^X y=x+z,\quad C_s^X(x+z)=k(x+z),\quad
 C_t^X y=ky,\quad C_t^X(x+z)=2y.
\]
These are exactly the specialized fine cell matrices (the coefficient $u+u^{-1}$ specializes to $2$). The quotient $V_C^X/F$ is generated by the image of $x$, on which $C_s^X$ acts by $k$ and $C_t^X$ by zero, as in the fine singleton. The basis $x,y,x+z$ exhibits the unitriangular adapted basis. The extension is not split over $R$: an invariant complement would have a generator lifting the quotient generator of the form $x+A y+B(x+z)$, with $A,B\in R$, annihilated by $C_t^X$. This forces $1+kA+2B=0$, impossible on evaluation at $v=1$ in $\ZZ$. Thus even for a single positive wall the integral filtration need not be an integral direct sum of fine cell modules.
\end{example}

\subsection{The type \texorpdfstring{$B$}{B} application}

\begin{theorem}[Hecke-algebra semicontinuity in type $B$]\label{thm:hecketransfer}
For every boundary weight $X$ of \eqref{eq:arrangement} and every incident open chamber, choose $Y$ as in \eqref{eq:commonwall}. The wall Hecke cell quotients $V_C^X$ admit the filtrations of Theorem~\ref{thm:generalhecke} by specialized chamber cell quotients $\overline V_D^Y$, with each constituent fine cell occurring once. At positive integer-ratio walls each nonzero one-sided section can be taken to be a single specialized fine cell module.
\end{theorem}
\begin{proof}
Section~\ref{sec:semi} establishes the refinement and augmented character identities (at the origin these are the ordinary regular cell filtrations). The noncritical classification and P4, P9 give fine irreducibility, bijective labeling and incomparability. The domino shape description gives inversion stability by \eqref{eq:inverse}; in the asymptotic chamber the recording and insertion bitableaux are likewise exchanged by inversion. The same facts apply in negative quadrants via sign reversal, and in ordered parameter groups by finite sign-preserving specialization. Theorem~\ref{thm:generalhecke} therefore applies. The positive-wall single-cell assertion follows from \eqref{eq:lowerchar} and the labelled fine-cell correspondence on both sides.
\end{proof}

\subsection{Cellular structures on the two-sided sections}

The following construction uses a signed cellular basis in the
open chamber with the two-sided cell order. The basis prescribed
by Bonnaf\'e and Jacon requires a further argument in
Section~\ref{sec:BJ}.

\begin{lemma}[Signed fine cellular bases]\label{lem:signedcell}
For every noncritical positive type $B$ weight there are signs $\epsilon_{S,T}=\epsilon_{T,S}\in\{\pm1\}$ such that the signed elements $\epsilon_{S,T}C_{w(S,T)}$ are a cellular basis, with index poset the two-sided cell order and with the involution $*$. Here $w(S,T)$ is the element with domino pair $(S,T)$.
\end{lemma}
\begin{proof}
For positive integral weights off the critical walls, integrality
and normalization hold by \cite[Proposition~2.3]{BGIL}.
For signed Kazhdan--Lusztig cellular bases in the absence of bad
primes see \cite[Example~4.2]{GeckFiniteCellular}. For the construction
with leading coefficients and the cell order see
\cite[Remark~5.1 and Theorems~5.2 and 5.5]{GeckLeading}.
We keep the domino indices of (H3) to obtain the coefficient
identity below.
Take integral weights. By (H3), each two-sided component of $J$ consists of signed matrix units with the specified insertion and recording indices. Their multiplication and involution are those recorded in Section~\ref{subsec:inputs}. Here and below, a signed change of basis means multiplication of individual basis vectors by units in $\{1,-1\}$.

In the two-sided cell quotient, left multiplication by an element $h$ preserves each fine left cell by P4 and P9. Write its coefficient of $C_{U,T}$ in $hC_{S,T}$ as $m_h^T(U,S)$. The function $\mathbf a$ is constant on a two-sided cell by P4. The mixed-parameter associativity P15 applies to endpoints in this cell, since their $\mathbf a$-values agree. In either side of that identity every nonzero intermediate term lies between the endpoints in the two-sided preorder, so also lies in the same cell. Thus the identity descends to the two-sided cell quotient. Taking the coefficient of its common degree $\mathbf a$ in the independent variable of the right structure constants shows that the right action by leading coefficients commutes with the left Hecke action. The commutation used here is the coefficient identity in
\cite[proof of Theorem~18.9, (a)--(b), revised edition]{LusztigBook}.
In particular the leading right action of $j_{T,V}$ sends $C_{S,T}$ to
\[
 \epsilon_{S,T}\epsilon_{T,V}\epsilon_{S,V}C_{S,V}.
\]
Comparing its composition with left multiplication on the two sides gives
\[
 m_h^V(U,S)=
 \epsilon_{U,T}\epsilon_{U,V}\epsilon_{S,T}\epsilon_{S,V}
 \,m_h^T(U,S).
\]
Thus in the signed basis the coefficients
$\epsilon_{S,T}\epsilon_{U,T}m_h^T(U,S)$ do not depend on $T$. These are precisely the cellular multiplication axioms of Graham and Lehrer \cite{GL} modulo strictly lower two-sided cells, and $*$ exchanges the indices by the symmetry of the signs. This proves the assertion (transport by $\dagger$ gives a signed basis for the other convention via \eqref{eq:dagger}).

For ordered-group weights, use Lemma~\ref{lem:specialize} as in \cite[Lemma~4.2]{TangDomino} with the signs of all nonzero exponents and their nonzero differences in the finitely many KL expansions, multiplication coefficients, and defining chamber forms. The resulting integral specialization preserves cells, orders and the coefficients without cancellations. In particular the signs and the cellular multiplication identities for the finitely many standard generators lift from the integral weight to the original group ring: the coefficient differences have support in the finite set on which the specialization is injective. The same argument includes the asymptotic chamber. Sign reversal gives the corresponding statement in the other quadrants, since its Hecke-algebra isomorphism takes each KL element to the new KL element up to a sign and commutes with inversion.
\end{proof}

\begin{theorem}[Cellular wall sections]\label{thm:walllayers}
In the comparison \eqref{eq:commonwall}, the specialized signed chamber basis is a cellular basis of $\Hh_X$. Each nonzero two-sided section of Theorem~\ref{thm:hecketransfer} has the structure of a cell layer for that basis: for its fine shape $\lambda$ it is isomorphic to $\Delta_\lambda\otimes_R\Delta_\lambda$ with multiplication and involution
\[
 (x\otimes y)(z\otimes t)=\phi_\lambda(y,z)x\otimes t,
 \qquad (x\otimes y)^*=y\otimes x,
\]
where $\Delta_\lambda$ is the specialized signed chamber cell module and $\phi_\lambda$ is its symmetric cellular bilinear form. The underlying bimodule structure uses the left action on the first factor and the right action via $*$ on the second factor. This assertion persists under arbitrary scalar extension. Here the term cellular layer refers to this precise subquotient structure, not to the stronger notion of a cellularly stratified algebra with specified compatible idempotents.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:signedcell} applies to $Y$. Its signed basis remains a basis after specializing $u=1$ by unitriangularity up to signs, and the cellular identities are equalities of coefficients which specialize. The coordinate ideals are unchanged by the signs. By Theorem~\ref{thm:hecketransfer}, each two-sided section is isomorphic to the corresponding specialized fine coordinate layer, preserving multiplication and involution.
The multiplication and involution on this layer now follow from
the cellular bilinear form construction of \cite[\S2]{GL},
with the right action transported by $*$. The tensor basis
identification and these coefficient identities commute with
arbitrary scalar extension. Compare also
\cite[Corollary~3.2]{GeckFiniteCellular} for base change.
\end{proof}

\begin{example}[Why the original wall basis is different]\label{ex:wallnoncell}
For equal positive parameters in $B_2$, the KL two-sided cells have cardinalities $1,6,1$ (the equal-parameter dihedral calculation in \cite[\S5.A]{BonnafeSemi}). Suppose that the original KL basis were a cellular basis for some index poset and the involution $*$. By cellular triangularity, every elementary left or right preorder step moves to a weakly smaller cellular index. Mutual reachability therefore forces all six elements of the middle two-sided cell to have the same cellular index. A cellular index contributes a square number of basis elements. A square at least six is at least nine, contradicting $\operatorname{rank}_R\Hh_{B_2}=8$. The argument also excludes merely changing the signs of the original wall elements. Theorem~\ref{thm:walllayers} supplies cellular sections of the wall quotient using the specialized chamber indices.
\end{example}

\section{The Bonnaf\'e--Jacon cellular datum and generic labels}\label{sec:BJ}

We prove the two conjectures in their specified basis and order. We first remove the signs from the cellular datum of Lemma~\ref{lem:signedcell}, and then replace its two-sided order by the required dominance order.

\subsection{Independence of the original cell matrices}

Fix positive integral weights with $ra<b<(r+1)a$ and keep $r$ fixed when passing to smaller ranks. Write $c_{S,T}$ for the image of $C_{w(S,T)}$ in the two-sided quotient of shape $\lambda$, and let $m_h^T(U,S)$ be the coefficient of $c_{U,T}$ in $hc_{S,T}$. By (H3) and P15 the signed matrix-unit computation in the proof of Lemma~\ref{lem:signedcell} gives
\begin{equation}\label{eq:BJsigntransfer}
 m_h^V(U,S)=\epsilon_{U,T}\epsilon_{U,V}
                 \epsilon_{S,T}\epsilon_{S,V}m_h^T(U,S).
\end{equation}
Thus the $m_h^T$ are independent of $T$ if the symmetric sign matrix $(\epsilon_{S,T})$ has rank one. Conversely, if the matrices are independent of $T$, take $h=C_{w(S,U)}$ and its coefficient of degree $\mathbf a(\lambda)$ in $m_h^T(S,U)$. The matrix-unit product gives $\epsilon_{S,U}\epsilon_{U,T}\epsilon_{S,T}$, so independence forces all two-by-two minors of the sign matrix to vanish.

For a partition $\lambda$ of core $\delta_r$ define
\[
 D_r(\lambda)=\#\{(i,j)\in\lambda\setminus\delta_r:
                      i\ {\rm even},\,j\ {\rm odd}\},\qquad
 F_r(\lambda)=\sum_{i\geq1}
 \left((i-1)r+\binom{i-1}{2}\right)(\lambda_i-(\delta_r)_i).
\]
We will use the involution case of Pietraho's sign identity \cite[Theorem~3.1]{PietrahoSign}:
\begin{equation}\label{eq:BJinvparity}
 (-1)^{\ell(d_T)}=(-1)^{D_r(\lambda)}.
\end{equation}
Indeed that identity for equal insertion and recording tableaux has exponent equal, modulo two, to the number of even-row even-column noncore squares plus the number of vertical dominoes. A vertical domino meets exactly one even row, while a horizontal domino contributes zero or two squares to the even rows. The resulting parity is precisely $D_r(\lambda)$.

The lattice comparison in \cite[Lemma~4.5]{TangP} allows changes
of sign on the coordinates. Here we need to compare the matrices
in the original bases for different last dominoes.
\begin{lemma}\label{lem:BJcorner}
Suppose the original cell matrices in rank $n-1$ depend only on shape, not on the recording tableau. In rank $n$, all columns of $(\epsilon_{S,T})$ indexed by tableaux whose last domino is horizontal are proportional. The analogous assertion holds for vertical last dominoes.
\end{lemma}
\begin{proof}
First take recording tableaux $T,T'$ with the same last corner. The two rank-$(n-1)$ left cells obtained by deleting that corner have a based isomorphism matching their insertion labels, by hypothesis. It preserves the right cells by (H1). Interchanging these cells by the map and its inverse and fixing the other cells gives a strongly KL-admissible map. Extend it from $W_{n-1}$ by the parabolic theorem \cite[Theorem~6.2]{BGVogan} recalled in Section~\ref{subsec:BJprelim}. Inverse insertion at the common corner in $P^r(w)$ returns the same last signed letter and the same prefix insertion tableau for $w=w(S,T)$ and $w(S,T')$. The minimal coset representative modulo the right parabolic $W_{n-1}$ is specified by that last letter, with the remaining absolute values in positive increasing order. The extension therefore changes $w(S,T)$ to $w(S,T')$, for every $S$. It gives equality of the two original cell matrices. Comparing their degree-$\mathbf a(\lambda)$ coefficients as above shows that their sign columns are proportional.

Now let $A,B$ be distinct horizontal removable dominoes in rows $i>j$ of $\lambda$. Both can be removed, in either order. After removing both, the end of row $i-1$ is a horizontal removable domino $C$: the row below has shortened by two, and if $j=i-1$ the original gap of at least two remains. This corner is strictly to the left of $B$ and above $A$. Indeed, if $j<i-1$, the length of row $i-1$ is at most $\lambda_j-2$, and if $j=i-1$ the corner is immediately to the left of $B$. The boundaries of $A,B$ meet at most at a point. Fill the remaining core-preserving diagram with any standard domino tableau and append $C,A,B$ with labels $n-2,n-1,n$. The tableau Vogan rule of Section~\ref{subsec:BJprelim} interchanges the labels on $A,B$. Its right star is a based left-cell isomorphism preserving insertion labels. Hence the two recording tableaux have equal matrices, and their sign columns are proportional. Combining this with the common-corner argument joins all horizontal endings. Negation of the word and transposition of the tableaux give the identical connection for vertical endings: ordinary Knuth stars commute with simultaneous negation, with the two descent conditions interchanged. This proves both assertions.
\end{proof}

\begin{lemma}\label{lem:BJparity}
For $q_r(\lambda)=(\alpha,\beta)$ one has
\[
 D_r(\lambda)+|\beta|\equiv F_r(\lambda)+F_r(\lambda^\top)\pmod2,
 \qquad
 n_{d_{T^\top}}=(-1)^{D_r(\lambda)+|\beta|}n_{d_T}.
\]
\end{lemma}
\begin{proof}
For the first equality start at the core. On adding a horizontal domino to row $i$ of previous length $l$, the change of $D_r$ is $1$ for even $i$ and zero for odd $i$. At the beta length $k\equiv r+1\pmod2$ the runner index of the moved bead is the parity of $l+k-i$, so $|\beta|$ increases by one precisely if that integer is odd. The total parity change is $l+r$. The change in $F_r(\lambda)$ is even; that in $F_r(\lambda^\top)$ is $(2l+1)r+\binom l2+\binom{l+1}{2}\equiv r+l$. Transposition preserves both sides of the asserted parity relation, since $D_r(\lambda)+D_r(\lambda^\top)=n$ and it exchanges the two quotient sizes. Vertical additions are therefore covered as well.

For the sign equality let $E$ be the generic $C^+$ character of $\lambda$, of bipartition $(\beta^\top,\alpha^\top)$, and $E'$ its dagger twist, the character of the transpose shape. The central element $T_{w_0}$ acts on $E$ by a nonzero scalar whose sign for positive real $v$ is $(-1)^{|\alpha|}$: the scalar is real and continuous, the positive-real Hecke algebra is split semisimple by the standard trace, and at $v=1$ the central sign change acts by this scalar. Put $d=d_T$. By $G_r(w_0d)=(T^\top,T^\top)$ and length additivity, $T_{w_0d}^\dagger=(-1)^{\ell(w_0d)}T_dT_{w_0}^{-1}$. Taking traces in the twisted representations and their leading signs gives
\[
 n_{d_{T^\top}}=(-1)^{\ell(w_0d)+|\alpha|}n_{d_T}.
\]
Now $\ell(w_0d)=n^2-\ell(d)$ and $|\alpha|+|\beta|=n$. Use \eqref{eq:BJinvparity} to finish.
\end{proof}

\begin{proposition}\label{prop:BJunsigned}
For positive integral weights satisfying $ra<b<(r+1)a$, the matrix $(\epsilon_{S,T})$ has rank one on each shape $\lambda$, and
\begin{equation}\label{eq:BJdiagonal}
 n_{d_T}=(-1)^{F_r(\lambda)}.
\end{equation}
Consequently the original $C^+$ cell matrices are independent of the recording index.
\end{proposition}
\begin{proof}
We prove the three assertions simultaneously by induction on $n$, with the unique empty domino tableau of core shape $\delta_r$ at $n=0$ as base case. Lemma~\ref{lem:BJcorner} and symmetry show that the sign matrix has rank at most two, and that the diagonal signs are constant within each last-domino orientation: proportional columns $T,T'$ with proportionality $\theta=\pm1$ have equal diagonals since $\epsilon_{T',T'}=\theta\epsilon_{T',T}=\theta^2\epsilon_{T,T}$.

Suppose a horizontal corner lies in row $i$. Remove two squares from each of rows $1,\ldots,i$, producing $\mu$ with the same core and $n-i$ dominoes. These are successive horizontal corner removals from the bottom upwards, so the diagram is a partition at every step. Take a diagonal-pair involution $d_0$ for shape $\mu$, and in $W_{n-i}\times\mathfrak S_i$ append the descending positive block $n,n-1,\ldots,n-i+1$ to its word. By the decreasing-block insertion rule \cite[\S3.3]{TangDomino}, the resulting involution $d$ has shape $\lambda$ and last corner in row $i$: the first new largest letter appends horizontally, and each next letter displaces the previously appended horizontal domino into the next row. All the extra dominoes are larger than the original labels, so every displacement is a full overlap of horizontal dominoes at the old row ends, and the last new domino is appended in row $i$. The two tableaux of this involution coincide by inversion. Its parabolic canonical basis is the tensor product of the basis for $d_0$ and the canonical symmetrizer for the type $A$ longest element. The latter has trace with leading sign $+1$. By the trace definition of the distinguished signs and induction, $n_d=n_{d_0}=(-1)^{F_r(\mu)}=(-1)^{F_r(\lambda)}$, since the change in $F_r$ is an even integer. By proportionality this formula holds for every horizontal ending in the current rank.

For a vertical ending apply Lemma~\ref{lem:BJparity} to the horizontal ending of the transpose and then the parity equality of that lemma. This proves \eqref{eq:BJdiagonal} for all tableaux. If both orientations occur, choose one representative of each. By column proportionality and symmetry, rank is determined by the corresponding two-by-two matrix, with equal diagonal entries $\kappa=(-1)^{F_r(\lambda)}$ and equal off-diagonal entries $\pm1$. Its determinant is zero. If only one orientation occurs the rank is already one. Apply \eqref{eq:BJsigntransfer} to finish the induction. The additional integral ratios in the asymptotic range are covered for the cellularity assertion by the original-basis asymptotic theorem \cite{GeckRelative} and \cite[Remark~2.4]{BGIL}.
\end{proof}

\begin{example}
For rank zero and shape $(2,2)$ the two standard tableaux are
\[
 \begin{array}{|c|c|}\hline 1&1\\\hline 2&2\\\hline\end{array}
 \qquad
 \begin{array}{|c|c|}\hline 1&2\\\hline 1&2\\\hline\end{array}.
\]
They have opposite last orientations and $F_0((2,2))=0$. The diagonal signs are both $+1$, so either possible off-diagonal sign gives rank one. More generally the proposition does not require all distinguished signs to be positive.
\end{example}

\subsection{Dominance compatibility}

We now relate the two-sided order to the partition dominance
order transported by $q_r$. The following lemma uses the symbol
majorization argument of \cite[proof of Lemma~4.6, p.~24]{TangP}
at the midpoint of the chamber. Compare \cite[\S\S5.5--5.6]{CGG}
for the passage from a matching of nodes to majorization in the
study of the $\mathbf a$-function. We need the individual partial
sums of the beta numbers for the given core.

\begin{lemma}\label{lem:BJmajor}
If the boxes of $q_r(\lambda)$ can be matched to the boxes of $q_r(\mu)$ with weakly increasing charged contents at $r<b/a<r+1$, then $\lambda\unlhd\mu$.
\end{lemma}
\begin{proof}
The sign of a content difference is unchanged upon replacing $b/a$ by $r+\tfrac12$. Write $(\alpha,\beta)=q_r(\lambda)$, and choose $N$ large enough to pad both quotient rows. At beta length $k=2N+r$ the odd runner has $N+r$ beads and the even runner has $N$ beads, so the multiset of half beta numbers of $\lambda$ is
\[
 Z_\lambda=\{\alpha_i+N+r+\tfrac12-i:1\leq i\leq N+r\}
       \sqcup\{\beta_i+N-i:1\leq i\leq N\}.
\]
This follows by starting at $\delta_r$ and adding boxes on the corresponding runner; the change from the parity in \eqref{eq:quotient} exchanges the runners. For $t\in\mathbb R$ put $G_t(x)=(x+1-t)_+-(x-t)_+$, where $x_+=\max(x,0)$. It is nondecreasing. Adding a quotient box of midpoint charged content $c$ increments a symbol entry whose previous value is $N-1+c$. Telescoping row by row gives
\[
 \sum_{z\in Z_\lambda}(z-t)_+
 -\sum_{z\in Z_{\delta_r}}(z-t)_+
 =\sum_{\square\in q_r(\lambda)}G_t(N-1+c(\square)).
\]
The matching implies the corresponding positive-part sum for $\lambda$ is at most that for $\mu$ for every $t$. The sums of their beta numbers are equal. The majorization criterion (the sum of the largest $j$ entries equals $\min_t(jt+\sum_z(z-t)_+)$) therefore gives the partial-sum inequalities for their decreasing beta numbers. Subtracting $k-i$ in each initial sum proves dominance.
\end{proof}

\begin{example}[The content comparison]
At rank zero with two dominoes take $\lambda=(2,2)$ and $\mu=(4)$. Their quotients are $((1),(1))$ and $((2),\varnothing)$. At charge $1/2$, the ordered lists of charged contents are $(0,1/2)$ and $(1/2,3/2)$, respectively. Using $N=2$, the corresponding half beta-number lists, in decreasing order, are
\[
 Z_\lambda=(5/2,2,1/2,0),\qquad Z_\mu=(7/2,1,1/2,0).
\]
The first partial sum increases and the other partial sums agree. Thus the dominance conclusion $(2,2)\unlhd(4)$ follows from the symbol calculation. The example illustrates why comparing full content lists gives a partial order rather than merely an inequality of spectral degrees.
\end{example}

\begin{theorem}[Dominance direction]\label{thm:BJdominance}
For every positive noncritical weight, $x\leq_{LR}y$ implies $\operatorname{sh}(P^r(x))\unlhd\operatorname{sh}(P^r(y))$.
\end{theorem}
\begin{proof}
First take positive integral weights with $ra<b<(r+1)a$. Label the local Cherednik standards by $\lambda$ via $U_\lambda=q_r(\lambda)$. By (L1) and Lemma~\ref{lem:BJmajor},
\begin{equation}\label{eq:BJdecomp}
 [\Delta(U_\lambda):L(U_\mu)]\ne0\quad\Longrightarrow\quad
 \lambda\unlhd\mu.
\end{equation}
We claim $\operatorname{Ext}^1_{\mathcal O_\mathcal R}(\Delta_\mathcal R(U_\lambda),\Delta_\mathcal R(U_\mu))=0$ whenever $\mu\not\lhd\lambda$, where $\lhd$ denotes strict dominance. In the special fibre the projective cover of $L(U_\lambda)$ has standard quotient $\Delta(U_\lambda)$ with kernel filtered by $\Delta(U_\nu)$ with $\nu\lhd\lambda$, by BGG reciprocity and \eqref{eq:BJdecomp}. A nonzero homomorphism from one of these standards to $\Delta(U_\mu)$ has a nonzero image, which is a quotient of a finite-length module with simple head $L(U_\nu)$. Every nonzero quotient has that head as a composition factor. Thus $L(U_\nu)$ occurs in the target, forcing $\mu\unlhd\nu\lhd\lambda$, a contradiction. Induction along the kernel filtration gives vanishing of its Hom into the target, and projectivity yields the Ext vanishing. The standards and the syzygies in a finite-projective-in-each-degree resolution over the finite free algebra model are free over the complete DVR $\mathcal R$. Reducing the Hom complex modulo $u$ gives the special-fibre Hom complex. The long exact cohomology sequence injects $\operatorname{Ext}^1_\mathcal R/u\operatorname{Ext}^1_\mathcal R$ into the special-fibre Ext. Nakayama's lemma proves the claimed vanishing.

Start with any linear-extension coordinate left-cell filtration of the regular module over $\CC[v,v^{-1}]$. Consider consecutive cell factors, the lower of shape $\mu$ and the upper of shape $\lambda$, with $\mu\not\unlhd\lambda$. They have distinct generic labels. The two-cell lifting (L2) and the just-proved Ext vanishing split their extension over the completion at every root of unity.
All nonzero roots of the Schur elements are roots of unity by
Section~\ref{subsec:BJprelim}. The coordinate complement lemma
\cite[Lemma~4.2]{ZhangOrder}, using the Laurent projection of
\cite[proof of Lemma~4.8, p.~29]{TangP}, now applies. Its conclusion
is that the complementary coordinates span a Hecke submodule.
Thus these factors can be interchanged without altering any other
term of the coordinate filtration.

Choose any linear extension of dominance on the shapes. Repeated adjacent interchanges put the cells in that order: whenever two adjacent shape labels occur in the reverse order they satisfy $\mu\not\unlhd\lambda$. The resulting flag is still a coordinate ideal flag with the same cell factors. Every coordinate left ideal is a lower set for the original left preorder, by the definition using generator coefficients. Hence each new flag is again a linear extension of that preorder on its cells, and the two-cell lifting (L2) applies at every step. Choosing a dominance linear extension that places a given lower set first proves that the span of each dominance lower set of shapes is a left ideal. By inversion it is also a right ideal. Vanishing of the forbidden multiplication coefficients over $\CC[v,v^{-1}]$ is already vanishing over $\ZZ[v,v^{-1}]$. Apply this to the dominance lower set of the shape of $y$ to prove the assertion. For integral ratios above the last wall, the asymptotic two-sided preorder is contained in bipartition dominance by \cite[Proposition~5.4]{GIa}; this is the order used in \cite[Corollary~6.4]{GeckRelative}. It agrees with $\unlhd_r$ for $r\ge n-1$ by \cite[Remark~3.2]{BonnafeJacon}. The general ordered-group case follows from the finite sign-preserving specialization of Lemma~\ref{lem:specialize}, retaining the chamber signs and the support of the generator coefficients as in the proof of Theorem~\ref{thm:semi}.
\end{proof}

\begin{remark}
Only this direction of the order statement is used. Tang's example in \cite[Remark~5.1]{TangDomino} at $n=5$, $a=2$, $b=1$ gives strictly dominance-comparable shapes whose elements are not comparable in the asserted direction of the two-sided preorder. Thus the equivalence in Bonnaf\'e--Jacon Conjecture A(c$^+$) must not be inferred from cellularity.
\end{remark}

\subsection{The exact datum and its generic modules}

The normalization in \cite[Remark~4.2]{BonnafeJacon} relates
the assertion about the basis to \cite[\S2.2, Conjecture~C]{BGIL}.
The conditional discussion in \cite[\S4.6]{BonnafeJacon} involves
a stronger order assertion. We need only
Theorem~\ref{thm:BJdominance} and the original coordinate
identities of Proposition~\ref{prop:BJunsigned}.
\begin{theorem}\label{thm:BJ}
Bonnaf\'e--Jacon Conjectures B and B$'$ of \cite[\S\S4.2--4.3]{BonnafeJacon} hold for every positive noncritical weight in type $B$. In Conjecture B the basis is precisely \eqref{eq:BJbasis} and the order is $\unlhd_r$; in Conjecture B$'$ the generic isomorphism is \eqref{eq:BJprime} with the specified bipartition label.
\end{theorem}
\begin{proof}
For integral weights satisfying $ra<b<(r+1)a$, Proposition~\ref{prop:BJunsigned} gives recording-index independence of the original $C^+$ same-shape multiplication matrices. Theorem~\ref{thm:BJdominance} makes the strictly lower dominance spans two-sided ideals. By (H1) and P4, P9, every surviving same-shape term lies in the corresponding recording fibre, so the two cellular axioms in Section~\ref{sec:prelim} hold for $C^+_{w(S,T)}$ with dominance order. The inversion axiom follows from the domino correspondence. Applying the algebra automorphism $\dagger$, which commutes with $*$, gives exactly $C_{w(S,T)}^\dagger$, with the same indexing and order; no additional signs are introduced. The quotient labelling is carried to the Bonnaf\'e--Jacon bitableaux by $\widetilde q_r$. For integral weights above the last wall, including integral ratios, \cite[Corollary~6.4]{GeckRelative} gives the cellularity of the original negative-exponent basis $C^+$, with the dominance order allowed by \cite[Proposition~5.4]{GIa}. Applying $\dagger$ gives \eqref{eq:BJbasis}. Use the coincidence of the orders $\unlhd_r$ for $r\ge n-1$ in \cite[Remark~3.2]{BonnafeJacon} and the asymptotic identification of the bitableau bijections in \cite[Remark~3.7]{BonnafeJacon}. For arbitrary ordered weights, retain the signs of every triangular exponent, the chamber forms, and all nonzero differences of exponents in the finite collection of generator multiplication coefficients and their same-shape differences. Lemma~\ref{lem:specialize}, applied as in \cite[Lemma~4.2]{TangDomino}, gives integral weights preserving these data. The specialized basis is the KL basis by uniqueness, and every required zero or equality of coefficients lifts by injectivity on each finite support. If $b>(n-1)a$, the usual asymptotic dominance order and bitableau labelling apply. This proves Conjecture B over the original group ring.

Fix a bitableau $T$ of shape $\lambda$. By the just-proved cellular multiplication identity its column identifies $S_\lambda$ with the original left-cell module of the recording tableau $\widetilde q_r^{-1}(T)$ with the action twisted by $\dagger$. In particular $S_\lambda$ is free over $\Aa$, and after augmentation its ordinary character is the irreducible of ordered bipartition $\lambda$, by (H1) and the simultaneous sign twist (for general ordered parameters use the same support-preserving integral specialization as above, which commutes with augmentation) (the $C^+$ ordinary label is $(\beta^\top,\alpha^\top)$ when $\lambda=(\alpha,\beta)$). The generic split algebra and Tits deformation bijection recalled in Section~\ref{subsec:BJprelim} now identify its generic class with $[V_\lambda]$: the augmented class is the image of exactly one generic simple class under the decomposition map. In the non-finitely-generated case this argument is performed over the subgroup generated by $a,b$, after which the isomorphism is extended to the larger fraction field. Semisimplicity implies the actual isomorphism $K\otimes_\Aa S_\lambda\cong V_\lambda$. This proves Conjecture B$'$ and not merely generic irreducibility without its label.
\end{proof}

\begin{example}
In $B_1$ with $b>0$, the prescribed basis is $1$ and $C_t^\dagger=-T_t+v^b$. The latter spans the lower cell ideal and $T_tC_t^\dagger=-v^{-b}C_t^\dagger$. The quotient affords the positive eigenvalue $v^b$. The bipartitions $(\varnothing,(1))$ and $((1),\varnothing)$ therefore have exactly the negative and positive generic labels, respectively, as required by Conjecture B$'$.
\end{example}

\begin{example}
For $B_2$ in the chamber $0<b<a$, the rank-zero domino shapes, the ordered bipartitions, and the dimensions of the generic cell modules are as follows. The rows are listed in increasing $\unlhd_0$ order, in agreement with \cite[Example~3.3]{BonnafeJacon}.
\[
\begin{array}{c|c|c}
\text{domino shape}&\text{bipartition label}&\dim_K(K\otimes_\Aa S_\lambda)\\ \hline
(1,1,1,1)&(\varnothing,(1,1))&1\\
(2,1,1)&((1,1),\varnothing)&1\\
(2,2)&((1),(1))&2\\
(3,1)&(\varnothing,(2))&1\\
(4)&((2),\varnothing)&1
\end{array}
\]
Both the order and the generic labels are relevant: reordering the rows by the asymptotic bipartition dominance order or twisting the column labels by sign would change the datum being asserted in the conjectures.
\end{example}

\begin{remark}
Conjecture B$'$ concerns the generic module and its label, not an identification of every integral cell lattice with the Dipper--James--Murphy Specht lattice. In the asymptotic case the latter comparison is studied in \cite{GIP}; our proof of \eqref{eq:BJprime} does not require such a comparison in intermediate chambers. This distinction is important when the parameters are further specialized.
\end{remark}

\begin{corollary}\label{cor:BJlayers}
At a chamber-to-wall specialization of Section~\ref{sec:hecketransfer} in the positive quadrant, the image of the exact Bonnaf\'e--Jacon basis \eqref{eq:BJbasis} is a cellular basis of the common wall algebra. After applying $\dagger$ to the wall filtration, each two-sided layer in Theorem~\ref{thm:walllayers} is a cellular layer for this specialized datum.
\end{corollary}
\begin{proof}
The basis and the cellular identities survive scalar extension \cite[Corollary~3.2]{GeckFiniteCellular}. The involution $\dagger$ is an algebra automorphism commuting with inversion and specialization. It sends the relevant coarse and fine coordinate ideals to those for the dagger bases; therefore the intersection filtration transports with its multiplication and involution. The cell multiplication and bilinear form are those for the specialized datum of Theorem~\ref{thm:BJ}, by the layer description in Theorem~\ref{thm:walllayers}.
\end{proof}

\begin{example}[A cellular bilinear form on the wall]
Return to Example~\ref{ex:B2filtration}, in the chamber $b>a$ and at its wall $b=a$. The four-element fine two-sided cell is indexed, in a suitable order of the two tableaux, by
\[
 (c_{ij})_{i,j=1,2}
 =
 \begin{pmatrix}
 b_t&b_{ts}\\ b_{st}&b_{sts}
 \end{pmatrix}
\]
in the corresponding layer, where $b_w$ denotes the specialized original $C^+$ element. By Theorem~\ref{thm:BJ} this is a cellular basis of the layer without further rescaling. Its transpose symmetry follows from inversion. Put $k=v+v^{-1}$. The quadratic relations and the identities in Example~\ref{ex:B2filtration} give
\[
 c_{11}^2=kc_{11},\qquad
 c_{11}c_{21}=c_{12}c_{11}=2c_{11},\qquad
 c_{12}c_{21}=2kc_{11}.
\]
Indeed the triple product $C_t^XC_s^XC_t^X$ equals $b_{tst}+2b_t$, and $b_{tst}$ vanishes in this fine layer. Its cellular form on the two-dimensional cell module therefore has Gram matrix
\[
 G=\begin{pmatrix} k&2\\ 2&2k\end{pmatrix},
 \qquad \det G=2k^2-4.
\]
The same formulas hold for the Bonnaf\'e--Jacon layer by $\dagger$. At $v=1$ the determinant is $4$; after further reduction modulo $2$ the entire form vanishes although the underlying layer still has dimension four. This illustrates why preservation of the cellular layer under base change does not imply preservation of semisimplicity.
\end{example}

\section*{Disclosure}
The author used OpenAI ChatGPT and Codex for literature searches,
proof drafting and editorial assistance and takes responsibility
for the mathematical content and the final text.


\begin{thebibliography}{99}
\setlength{\itemsep}{3.5pt plus .3pt minus .2pt}

\bibitem{BarbaschVogan} D.~Barbasch and D.~Vogan, Primitive ideals and orbital integrals on complex classical groups, \emph{Math. Ann.} \textbf{259} (1982), 153--199.

\bibitem{BGVogan} C.~Bonnaf\'e and M.~Geck, Hecke algebras with unequal parameters and Vogan's left cell invariants, \href{https://arxiv.org/abs/1502.01661}{arXiv:1502.01661} (2015).

\bibitem{BGIL} C.~Bonnaf\'e, M.~Geck, L.~Iancu and T.~Lam, On domino insertion and Kazhdan--Lusztig cells in type $B_n$, in \emph{Representation Theory of Algebraic Groups and Quantum Groups}, Progress in Mathematics \textbf{284}, Birkh\"auser, 2010, 33--54; \href{https://arxiv.org/abs/math/0609279}{arXiv:math/0609279v2}.

\bibitem{BI} C.~Bonnaf\'e and L.~Iancu, Left cells in type $B_n$ with unequal parameters, \emph{Represent. Theory} \textbf{7} (2003), 587--609.

\bibitem{BonnafeAsym} C.~Bonnaf\'e, Two-sided cells in type $B$ in the asymptotic case, \emph{J. Algebra} \textbf{304} (2006), 216--236.

\bibitem{BonnafeCells} C.~Bonnaf\'e, On Kazhdan--Lusztig cells in type $B$, \emph{J. Algebraic Combin.} \textbf{31} (2010), 53--82.

\bibitem{BonnafeDyer} C.~Bonnaf\'e and M.~Dyer, Semidirect product decomposition of Coxeter groups, \emph{Comm. Algebra} \textbf{38} (2010), 1549--1574.

\bibitem{BonnafeErratum} C.~Bonnaf\'e, Erratum to: On Kazhdan--Lusztig cells in type $B$, \emph{J. Algebraic Combin.} \textbf{35} (2012), 515--517.

\bibitem{BonnafeJacon} C.~Bonnaf\'e and N.~Jacon, Cellular structures on Hecke algebras of type $B$, \emph{J. Algebra} \textbf{321} (2009), 3089--3111; \href{https://arxiv.org/abs/0712.3662}{arXiv:0712.3662v3}.

\bibitem{BonnafeSemi} C.~Bonnaf\'e, Semicontinuity properties of Kazhdan--Lusztig cells, \emph{New Zealand J. Math.} \textbf{39} (2009), 171--192; \href{https://arxiv.org/abs/0808.3522}{arXiv:0808.3522}.

\bibitem{Bowman} C.~Bowman, The many integral graded cellular bases of Hecke algebras of complex reflection groups,
\href{https://arxiv.org/abs/1702.06579v9}{arXiv:1702.06579v9}.

\bibitem{CGG} M. Chlouveraki, I. Gordon and S. Griffeth,
Cell modules and canonical basic sets for Hecke algebras from Cherednik algebras,
Contemp. Math. 562 (2012), 77--89, \href{https://arxiv.org/abs/1104.4070v2}{arXiv:1104.4070v2}.

\bibitem{DJM} R.~Dipper, G.~James and G.~Murphy, Hecke algebras of type $B_n$ at roots of unity, \emph{Proc. London Math. Soc.} (3) \textbf{70} (1995), 505--528.

\bibitem{DunklGriffeth} C.~F.~Dunkl and S.~Griffeth, Generalized Jack polynomials and the representation theory of rational Cherednik algebras, \emph{Selecta Math. (N.S.)} \textbf{16} (2010), 791--818.

\bibitem{EW} B.~Elias and G.~Williamson, The Hodge theory of Soergel bimodules, \emph{Ann. of Math.} \textbf{180} (2014), 1089--1136.

\bibitem{GarfinkleI} D.~Garfinkle, On the classification of primitive ideals for complex classical Lie algebras, I, \emph{Compositio Math.} \textbf{75} (1990), 135--169.

\bibitem{GarfinkleII} D.~Garfinkle, On the classification of primitive ideals for complex classical Lie algebras, II, \emph{Compositio Math.} \textbf{81} (1992), 307--336.

\bibitem{GarfinkleIII} D.~Garfinkle, On the classification of primitive ideals for complex classical Lie algebras, III, \emph{Compositio Math.} \textbf{88} (1993), 187--234.

\bibitem{GarfinkleVogan} D.~Garfinkle and D.~A.~Vogan, Jr., On the structure of Kazhdan--Lusztig cells for branched Dynkin diagrams, \emph{J. Algebra} \textbf{153} (1992), 99--120.

\bibitem{GeckFiniteCellular} M.~Geck, Hecke algebras of finite type are cellular, \emph{Invent. Math.} \textbf{169} (2007), 501--517.

\bibitem{GeckHalls} M.~Geck and A.~Halls, On the Kazhdan--Lusztig cells in type $E_8$, \emph{Math. Comp.} \textbf{84} (2015), 3029--3049; \href{https://arxiv.org/abs/1401.6804}{arXiv:1401.6804}.

\bibitem{GeckInd} M.~Geck, On the induction of Kazhdan--Lusztig cells, \emph{Bull. London Math. Soc.} \textbf{35} (2003), 608--614.

\bibitem{GeckLeading} M.~Geck, Leading coefficients and cellular bases of Hecke algebras, \emph{Proc. Edinburgh Math. Soc.} \textbf{52} (2009), 653--677.

\bibitem{GeckMurphy} M.~Geck, Kazhdan--Lusztig cells and the Murphy basis, \emph{Proc. London Math. Soc.} \textbf{93} (2006), 635--665.
\href{https://arxiv.org/abs/math/0504217}{arXiv:math/0504217}.

\bibitem{GeckRelative} M.~Geck, Relative Kazhdan--Lusztig cells, \emph{Represent. Theory} \textbf{10} (2006), 481--524.
\href{https://arxiv.org/abs/math/0504216v2}{arXiv:math/0504216v2}.

\bibitem{GeckPfeiffer} M.~Geck and G.~Pfeiffer, \emph{Characters of Finite Coxeter Groups and Iwahori--Hecke Algebras}, London Mathematical Society Monographs, New Series \textbf{21}, Oxford University Press, 2000.

\bibitem{GGOR} V.~Ginzburg, N.~Guay, E.~Opdam and R.~Rouquier, On the category $\mathcal O$ for rational Cherednik algebras, \emph{Invent. Math.} \textbf{154} (2003), 617--651.

\bibitem{GIP} M.~Geck, L.~Iancu and C.~Pallikaros, Specht modules and Kazhdan--Lusztig cells in type $B_n$, \emph{J. Pure Appl. Algebra} \textbf{212} (2008), 1310--1320.

\bibitem{GIa} M.~Geck and L.~Iancu, Lusztig's $a$-function in type $B_n$ in the asymptotic case, \emph{Nagoya Math. J.} \textbf{182} (2006), 199--240.

\bibitem{GL} J.~J.~Graham and G.~I.~Lehrer, Cellular algebras, \emph{Invent. Math.} \textbf{123} (1996), 1--34.

\bibitem{Howse} E.~Howse, Vogan classes in type $B_n$, \emph{Algebraic Combin.} \textbf{2} (2019), 1033--1057.

\bibitem{HowsePietraho} E.~Howse and T.~Pietraho, Kazhdan--Lusztig left cells in type $B_n$ for intermediate parameters, \href{https://arxiv.org/abs/1902.09301}{arXiv:1902.09301} (2019).

\bibitem{KL} D.~Kazhdan and G.~Lusztig, Representations of Coxeter groups and Hecke algebras, \emph{Invent. Math.} \textbf{53} (1979), 165--184.

\bibitem{Lam} T.~Lam, Growth diagrams, domino insertion and sign-imbalance, \emph{J. Combin. Theory Ser. A} \textbf{107} (2004), 87--115.

\bibitem{LusztigBook} G.~Lusztig, \emph{Hecke Algebras with Unequal Parameters}, CRM Monograph Series \textbf{18}, American Mathematical Society, 2003. Revised edition (2014), \href{https://arxiv.org/abs/math/0208154v2}{arXiv:math/0208154v2}.

\bibitem{LusztigCells} G.~Lusztig, Left cells in Weyl groups, in \emph{Lie Group Representations, I}, Lecture Notes in Mathematics \textbf{1024}, Springer, 1983, 99--111.

\bibitem{McGovernD} W.~M.~McGovern, Left cells and domino tableaux in classical Weyl groups, \emph{Compositio Math.} \textbf{101} (1996), 77--98.

\bibitem{McGovernErrata} W.~M.~McGovern, Errata and a new result on signs, \emph{Compositio Math.} \textbf{117} (1999), 117--121.

\bibitem{PietrahoConstruct} T.~Pietraho, Cells and constructible representations in type $B$, \emph{New York J. Math.} \textbf{14} (2008), 411--430.

\bibitem{PietrahoEquiv} T.~Pietraho, Equivalence classes in the Weyl groups of type $B_n$, \emph{J. Algebraic Combin.} \textbf{27} (2008), 247--262.

\bibitem{PietrahoKnuth} T.~Pietraho, Knuth relations for the hyperoctahedral groups, \emph{J. Algebraic Combin.} \textbf{29} (2009), 509--535.

\bibitem{PietrahoModules} T.~Pietraho, Module structure of cells in unequal-parameter Hecke algebras, \emph{Nagoya Math. J.} \textbf{198} (2010), 23--45.

\bibitem{PietrahoRelation} T.~Pietraho, A relation for domino Robinson--Schensted algorithms, \emph{Ann. Comb.} \textbf{13} (2010), 519--532; \href{https://arxiv.org/abs/math/0603654}{arXiv:math/0603654}.

\bibitem{PietrahoSign} T.~Pietraho, Sign under the domino Robinson--Schensted maps, preprint, \href{https://arxiv.org/abs/1301.1356}{arXiv:1301.1356} (2013).

\bibitem{PMG} T.~Pietraho, W.~M.~McGovern and D.~Garfinkle, On the classification of primitive ideals for complex classical Lie algebras, IV, \href{https://arxiv.org/abs/2309.02363}{arXiv:2309.02363}.

\bibitem{Rouquier} R.~Rouquier, $q$-Schur algebras and complex reflection groups, \emph{Mosc. Math. J.} \textbf{8} (2008), 119--158.

\bibitem{Sagan} B.~E.~Sagan, \emph{The Symmetric Group: Representations, Combinatorial Algorithms, and Symmetric Functions}, second edition, Graduate Texts in Mathematics \textbf{203}, Springer, 2001.

\bibitem{Serre} J.-P.~Serre, \emph{Linear Representations of Finite Groups}, Graduate Texts in Mathematics \textbf{42}, Springer-Verlag, New York, 1977.

\bibitem{TangDomino} Q.~Tang, Domino insertion and cells in type $B$, Hexagon preprint \href{https://hexagonmath.org/2611.00405v1}{2611.00405v1} (2026).

\bibitem{TangP} Q.~Tang, Lusztig's conjectures for $B_n$, $\widetilde B_n$, and $\widetilde C_n$, Hexagon preprint \href{https://hexagonmath.org/2611.00205v3}{2611.00205v3} (2026), especially \S4.

\bibitem{Taskin} M.~Ta\c{s}k\i n, Plactic relations for $r$-domino tableaux, \emph{Electron. J. Combin.} \textbf{19} (2012), no.~1, Paper~P38; \href{https://arxiv.org/abs/0803.1148}{arXiv:0803.1148v3}.

\bibitem{vanLeeuwen} M.~A.~A.~van Leeuwen, The Robinson--Schensted and Sch\"utzenberger algorithms, an elementary approach, \emph{Electron. J. Combin.} \textbf{3} (1996), no.~2, Research Paper~R15.

\bibitem{ZhangMolecules} Y.~Zhang, \emph{Domino insertion and Kazhdan--Lusztig molecules in types $B$ and $D$}, manuscript.

\bibitem{ZhangOrder} Y.~Zhang, The Kazhdan--Lusztig order, recursive induction and alternating paths,
Hexagon preprint \href{https://hexagonmath.org/2612.03881v1}{2612.03881v1} (2026).

\end{thebibliography}
\end{document}